\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Single-site identification of Bose--Hubbard graphs: collective reconstruction and low-excitation limits},pdfauthor={Mark Gladden},pdfsubject={Single-site Bose--Hubbard graph identification and low-excitation limits}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Lie}{Lie}

\newcommand{\C}{\mathbb C}

\newcommand{\one}{\mathbf 1}
\newcommand{\vac}{\Omega}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\title{Single-site identification of Bose--Hubbard graphs:\\collective reconstruction and low-excitation limits}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can an interacting oscillator network be identified from one accessible site? We prove that a connected simple Bose--Hubbard graph of known finite order is determined, up to root-preserving isomorphism, by vacuum-started coherent driving and phase-sensitive state readout at one root, when the common positive hopping and onsite Kerr coefficients are known. The proof converts root responses into collective interior polynomials, calibrates their coefficients from measured moments, and reads adjacency on a permutation-symmetric occupation shell. A quantitative cutoff argument connects this algebra to bounded observations at nonnegative times. Exact identification nevertheless coexists with strong low-excitation obstructions: cones over strongly regular graphs with equal parameters have identical root-controlled processes at total-number cap three, while a retained four-particle return certificate distinguishes the rook and Shrikhande cones. In the uncapped experiment, their terminal photon-count distributions differ by at most $O(F^8)$ at drive area $F$, implying a necessary $\Omega(F^{-8})$ scaling in terminal-count trials for fixed discrimination error. The construction is finite but supplies no efficient or noise-stable reconstruction guarantee. Its finite reconstruction core and undriven Hamiltonian domain have scoped Lean verification; the observation bridge is proved analytically.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}\label{sec:introduction}
Suppose a network of identical interacting oscillators can be driven and measured at only one site. Which aspects of its connectivity are determined by that experiment? Linear response can leave a large dark subspace. Increasing a drive in deterministic classical mean-field dynamics need not remove the ambiguity: for a cone over a regular graph, the equal-amplitude interior manifold is invariant under every root waveform from zero initial field. The question is whether quantum occupation and onsite collisions reveal information that remains absent from those responses.

Boundary tomography of interacting bosonic networks already has a precise experimental and mathematical foundation. Saxena, Abbasgholinejad, Majumdar, and Trivedi reconstruct Bose--Hubbard parameters using boundary transmission and two-photon correlations when the accessible set infects the graph~\cite{saxena2024}. Their model allows substantially richer unknown parameters and includes scattering and loss. Here the unknown is the unweighted topology, the common coefficients are known, and the ideal data include arbitrary finite sequences of root drives and phase-sensitive root observables. These assumptions support an all-connected-graph identification statement, whose experimental cost remains unresolved. The comparison is an exchange of assumptions: broader graph coverage here relies on known homogeneous coefficients, vacuum resets, an exact phase reference, and unrestricted finite response order. It does not extend the boundary-tomography protocol to the same experimental setting.

The appropriate language is input-output equivalence. Burgarth and Yuasa give its quantum-system formulation and its relation to response words~\cite{burgarth2012}. Kato and Yamamoto study Bayesian structure estimation from continuous measurement on one spin, with numerical demonstrations and identifiability limitations~\cite{kato2014}. Topology reconstruction with a single movable probe has also been studied for harmonic networks~\cite{nokkala2016networks}; that protocol couples the probe successively to individual nodes and selected node pairs. Here the accessible physical root remains fixed. We use an explicit polynomial construction, because full controllability and a unitary classification of all indistinguishable systems are not premises of the present model. Graph automorphisms may still prevent individual interior addressing.

Interactions as graph discriminators are likewise established. Shiau, Joynt, and Coppersmith, and Gamble and collaborators, studied dynamical graph tests and interaction-enhanced multiparticle walks~\cite{shiau2005,gamble2010}. Smith proved that, for every fixed particle number, the corresponding interacting-walk Green-function invariant has nonisomorphic counterexamples~\cite{smith2010}. This is a limitation of that invariant, not a theorem about every possible rooted control protocol. Complete graph invariants also arise from globally encoded Gaussian boson sampling~\cite{bradler2021}. Our question concerns an already-existing unknown network accessed through one root. Its answer uses occupation and response order that can grow with graph size, and does not supply a fixed-particle or computational shortcut.

The main result is therefore an identifiability theorem for a specified input-output experiment. It neither requires individual interior addressing nor asserts full controllability of the many-body system.

The main construction has three parts. A root oscillator tag turns an interior associative algebra into accessible vacuum expectations. A positive cubic propagation rule reaches every interior component, and finitely many response moments determine the same collective normalizer whenever two systems have the same data. A shell containing every assignment of distinct occupation numbers then converts filtered hopping into Boolean adjacency tests. We connect these polynomial expressions to actual bounded observations by a cutoff estimate that counts excursions above the cutoff and their returns. Finally, a common three-excitation module on strongly regular cones and a photon-counting bound show why ideal completeness can coexist with severe low-resource indistinguishability.

\section{Model, data, and main statement}\label{sec:model}
Let $(G,r)$ be a finite connected simple undirected graph with known $N$ vertices and one distinguished accessible root. On bosonic Fock space over $\C^N$, let $a_v$ be the usual annihilation operators, $n_v=a_v^\dagger a_v$, and $\mathcal N=\sum_v n_v$. We use $\hbar=1$ and the Hamiltonian
\begin{equation}\label{eq:model}
H_G=J\sum_{\{u,v\}\in E(G)}(a_u^\dagger a_v+a_v^\dagger a_u)
 +\frac U2\sum_v n_v(n_v-1),
\end{equation}
with the same known $J,U>0$ in every candidate graph. The sign of the hopping in \eqref{eq:model} is part of the convention. A known common frequency term $\omega\mathcal N$ is removed in a known rotating frame. The allowed complex root drive includes the corresponding phase modulation.

Every trial begins in the global vacuum $\vac$. Only $a=a_r$ is driven, through
\begin{equation}\label{eq:drive}
H_G+\beta(t)a^\dagger+\overline{\beta(t)}a.
\end{equation}
It is enough to consider finitely many constant segments in the rotating frame. A final reduced root density matrix is the ideal output. Equality of data means equality for the same specified drive history and duration, including its phase reference. Exact expectations are assumed; neither finite-precision tomography nor an inexpensive implementation of every root observable is built into this premise.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{root_access.pdf}
\caption{Observation model. A known finite number of identical Kerr modes occupies an unknown connected simple graph. Coherent driving and final state readout are available at the root alone. All edges share the known hopping $J$ and all sites the known Kerr coefficient $U$. The illustrated edges are schematic; the theorem allows any connected simple topology. The output is a final root state after each fresh vacuum preparation.}\label{fig:access}
\end{figure}

For the proof, only three physical settings are required:
\begin{equation}\label{eq:settings}
\begin{aligned}
A_0&=H_G,& A_1&=H_G+J(a+a^\dagger),\\
A_2&=H_G+iJ(a^\dagger-a),& K_j&=A_j/J.
\end{aligned}
\end{equation}
For an integer $B\ge1$, define the bounded root ladder and two Hermitian readouts
\begin{equation}\label{eq:readouts}
\begin{aligned}
a_B&=\sum_{s=1}^{B}\sqrt s\ket{s-1}\bra{s},\\
q_B&=\frac{a_B+a_B^\dagger}{2\sqrt B},\qquad
p_B=\frac{i(a_B^\dagger-a_B)}{2\sqrt B}.
\end{aligned}
\end{equation}
Identity operators on the interior are implicit. Both readout norms are at most one, and $\sqrt B(q_B+i p_B)=a_B$. These number-truncated quadratures are determined by root tomography. Root photon counts alone do not determine them. The readout cutoff $B$ is separate from the total-number dynamical cutoff introduced below.

\begin{theorem}[Ideal single-site identification]\label{thm:identification}
Consider two graphs satisfying the preceding assumptions, with the same known $N,J,U$. If their vacuum-started reduced root states agree for every finite sequence of the settings \eqref{eq:settings} at nonnegative durations, then the graphs are root-preservingly isomorphic. Equality of the bounded readout signals in \eqref{eq:readouts} for every nonnegative duration vector on the construction's finite word lists and readout cutoffs already suffices.
\end{theorem}

Here finite word lists specify finitely many types of control history, not a finite noisy sample budget. The equality premise concerns their exact signal functions of duration. Section~\ref{sec:bridge} also gives a finite-duration separating statistic for each fixed distinguishable pair.

There is no exceptional positive $U/J$ set in the construction. The theorem is an exact identifiability statement. Unknown graph order, unknown or inhomogeneous coefficients, signed or complex edge weights, thermal preparation, loss, and a hard-core replacement of the oscillators are outside its hypotheses. The complete scalar-return family $\bra{k_r}e^{-itH_G}\ket{k_r}$ is a narrower dataset whose completeness is not proved here.

We prove the theorem by first identifying the finite polynomial information that distinguishes graphs (Section~\ref{sec:algebra}), then showing that it is fixed by the physical observations (Section~\ref{sec:bridge}). This order keeps algebraic accessibility separate from an assumption of physical implementation of each synthesized polynomial.

\paragraph{How to read the proof.}
Three different objects enter the argument. The physical data are means of the bounded root observables $q_B,p_B$ after specified drive histories. The intermediate objects are finite nested commutators (\emph{response words}) and collective interior polynomials. The final object is the scalar target test $\Phi_F(G)$ in \eqref{eq:target-indicator}. Section~\ref{sec:algebra} constructs that test without naming an interior site; Section~\ref{sec:bridge} proves that the physical data determine it. The low-excitation results in Section~\ref{sec:cones} then concern restricted versions of this same experiment.

\begin{table}[tb]
\centering\small
\begin{tabularx}{\columnwidth}{@{}lX@{}}
\toprule
Symbol & Role in the argument\\
\midrule
$N=n+1$ & Known total number of sites; $n$ interior sites.\\
$B$ & Root readout cutoff in $q_B,p_B$.\\
$Q$ & Auxiliary total-number cap used to justify responses.\\
$M$ & Interior occupation of the algebraic shell; not a preparation requirement.\\
$R$ & Upper bound on distance from the root; $R=n$ is always sufficient.\\
\bottomrule
\end{tabularx}
\caption{Distinct sizes and cutoffs. The physical identification experiment is uncapped.}\label{tab:notation}
\end{table}

\section{Reconstruction from root words}\label{sec:algebra}
The case $N=1$ is immediate; assume $n=N-1\ge1$ throughout the construction. All polynomial identities in this section act on the common finite-occupation core. Write $\mathsf B=V(G)\setminus\{r\}$ and
\begin{equation}\label{eq:split}
\begin{aligned}
H_G&=U D_r+J(a^\dagger b_0+a b_0^\dagger)+H_{\mathsf B},\\
D_r&=\tfrac12(a^\dagger)^2a^2,\qquad
b_0=\sum_{v\sim r}a_v.
\end{aligned}
\end{equation}
The interior graph can be disconnected. Each of its components meets the root-neighbor set.

\subsection{The root tag and associative products}
A root tag is a polynomial factor in the accessible oscillator multiplying an interior expression. It lets root commutators encode products of interior operators, even though those operators cannot be applied as separate controls. The point of the following construction is access to their vacuum expectations.

Let $\mathfrak L=\Lie_{\C}(H_G,a,a^\dagger)$, and let $\mathcal A$ be the smallest unital $*$-algebra of interior polynomials containing $b_0,b_0^\dagger$ and closed under $X\mapsto[H_{\mathsf B},X]$. The following identities extract the root Kerr term, the neighbor sum, and the interior drift:
\begin{equation}\label{eq:extraction}
\begin{aligned}
{}[a^\dagger,[a,H_G]]&=-2Un_r,\\
V_r:=[n_r,[n_r,H_G]]&=J(a^\dagger b_0+a b_0^\dagger),\\
[a,V_r]&=Jb_0,\\
C_r:=([a,H_G]-Jb_0)/U&=a^\dagger a^2,\\
[C_r,C_r^\dagger]&=6D_r+2n_r.
\end{aligned}
\end{equation}
Thus these operators and $H_{\mathsf B}$ belong to $\mathfrak L$. Moreover, $[n_r,V_r]$ separates $a^\dagger b_0$ and $a b_0^\dagger$. The recursion $[a^p,C_r]=p a^{p+1}$ gives every pure root power. Normal ordering of $[a^{q+1},(a^\dagger)^{p+1}]$, followed by induction on total degree, gives every root polynomial. This is the established nonlinear polynomial-generation mechanism of continuous-variable control~\cite{lloyd1999}; the use below concerns access through the fixed unknown graph.

\begin{lemma}[Root tag]\label{lem:tag}
For every $X\in\mathcal A$ and every root polynomial $R$, $RX\in\mathfrak L$. Consequently the vacuum functional $\phi(X)=\bra{\vac}X\ket{\vac}$ is determined by finite formal root-response words.
\end{lemma}
\begin{proof}
For $X=1$, the claim follows from root polynomial generation. The seed $b_0$ follows from $a^\dagger b_0$: the map $P\mapsto[P,a^\dagger]$ is onto the root polynomial algebra. The adjoint seed is analogous. Derivation closure uses $[H_{\mathsf B},RX]=R[H_{\mathsf B},X]$. For multiplication, the exact identity
\begin{equation}\label{eq:tag-product}
[a^2X,a^\dagger Y]-[aX,a^\dagger aY]=aXY
\end{equation}
holds without requiring $X$ and $Y$ to commute. Its common $a^\dagger a^2[X,Y]$ terms cancel. Commutation with root polynomials supplies every root tag of $XY$. Finally,
\begin{equation}\label{eq:tag-readout}
[a^\dagger X,a]=-X
\end{equation}
converts the tag into the desired vacuum functional. Expanding a Lie expression into adjoint words is a finite use of the Jacobi identity. Section~\ref{sec:bridge} justifies reading these words from bounded physical observations.
\end{proof}
No exponential of $RX$ is assumed available as a physical gate. In particular, the proof does not identify arbitrary many-body equivalences with a second quantization of a one-particle unitary.

\subsection{Positive propagation through the interior}
Let $A$ now denote the adjacency matrix of $G[\mathsf B]$, and put $b_w=\sum_{v\in\mathsf B}w_v a_v$ for real $w$. Exact commutators give
\begin{equation}\label{eq:cubic-building}
\begin{aligned}
F_w&=[b_w,H_{\mathsf B}],\qquad
P_w=U^{-1}[b_w,F_w],\\
Q_w&=\tfrac12[P_w,b_w^\dagger]=b_{w^{\odot3}},\\
T_w&=\frac{[F_w^\dagger,P_w]+4[Q_w,H_{\mathsf B}]+2UQ_w}{2J}\\
&=b_{\,2A(w^{\odot3})-w^{\odot2}\odot(Aw)}.
\end{aligned}
\end{equation}
Here $\odot$ denotes entrywise multiplication. The factor four cancels the onsite cubic terms. Appendix~\ref{app:algebra} gives the intermediate identity and the order bookkeeping.

Start with $w_0=\one_{N(r)}$ on the interior. Choose the same scalar schedule for every graph with $n$ interior vertices:
\begin{equation}\label{eq:positive-schedule}
\begin{aligned}
B_0^{\rm wt}&=1,\quad c_k=(n-1)(B_k^{\rm wt})^2+1,\\
B_{k+1}^{\rm wt}&=3(n-1)(B_k^{\rm wt})^3+B_k^{\rm wt},\\
w_{k+1}&=c_kw_k+2A(w_k^{\odot3})-w_k^{\odot2}\odot(Aw_k).
\end{aligned}
\end{equation}
The superscript distinguishes the weight bound from the readout cutoff $B$. If $0\le w_{k,v}\le B_k^{\rm wt}$, then
\begin{equation}\label{eq:positive-support}
\begin{aligned}
w_{k+1}&\ge w_k+2A(w_k^{\odot3})\ge0,\\
\supp w_{k+1}&=\supp w_k\cup N_{G[\mathsf B]}(\supp w_k).
\end{aligned}
\end{equation}
Indeed, $w_{k,v}^2(Aw_k)_v\le(n-1)(B_k^{\rm wt})^2w_{k,v}$; at an old zero coordinate the next value is positive precisely when an old positive neighbor exists. The displayed upper bound propagates as well. All positive weights are integers. If $R$ bounds the root eccentricity, $w=w_{R-1}$ is positive on every interior vertex. The worst-case choice $R=n$ requires no topological knowledge beyond connectedness.

The positive shift matters. Without it, the transfer can create negative weights and subsequent recovery from even moments is ambiguous. The procedure propagates a collective polynomial; it never selects a physically named interior site.

\subsection{One common normalizer from measured moments}
The Hadamard identity
\begin{equation}\label{eq:hadamard}
[[b_u,[b_v,H_{\mathsf B}]],b_z^\dagger]
=2U b_{u\odot v\odot z}
\end{equation}
constructs odd powers of the positive vector $w$. Root tagging then makes the scalar commutators
\begin{equation}\label{eq:calibration}
[b_{w^{\odot(2q-1)}},b_w^\dagger]
=p_q I,\qquad p_q=\sum_{v\in\mathsf B}w_v^{2q},\quad 1\le q\le n,
\end{equation}
accessible. Newton identities recover the multiset of $w_v^2$ from these power sums, including multiplicities. Let $v_1,\ldots,v_s$ be the distinct positive square roots. The odd polynomial
\begin{equation}\label{eq:normalizer}
p(x)=x\sum_{j=1}^{s}\frac1{v_j}
 \prod_{\ell\ne j}\frac{x^2-v_\ell^2}{v_j^2-v_\ell^2}
\end{equation}
has degree at most $2n-1$ and satisfies $p(v_j)=1$. Hence
\begin{equation}\label{eq:collective}
b_{p(w)}=\sum_{v\in\mathsf B}a_v=:b_{\one}\in\mathcal A.
\end{equation}

There is no assumption that the unknown graph supplies its normalizer. If two graphs have equal root data, their moments \eqref{eq:calibration} agree, so the numerical polynomial \eqref{eq:normalizer} and the resulting literal root recipe are the same. If the moments differ, those data already distinguish the graphs. This exact implication is not a stability claim for noisy moment inversion. Only the multiset of weights is recovered; no weight is assigned to a named interior site. Repeated weights are permitted, because interpolation uses their distinct positive values.

From $b_{\one}$ one obtains $\sum_v a_v^\dagger a_v^2$ by a cancellation of the linear hopping term, and then every collective onsite polynomial $\sum_v f(n_v)$ by the same pure-power and normal-order induction. The cancellation is written explicitly in Appendix~\ref{app:algebra}. Uniform onsite functions are sufficient for reconstruction; individual site controls are unnecessary.

\subsection{An occupation shell that reads adjacency}
Assign abstract labels $m_i=3i$, $0\le i<n$, with
\begin{equation}\label{eq:shell-size}
M=\sum_i m_i=\frac{3n(n-1)}2.
\end{equation}
The spacing by three is the decoding device: one hop changes a receiver label to residue one and a donor label to residue two modulo three. The shell $\mathcal S$ consists of the $n!$ normalized interior number states whose occupation multiset is these labels. It includes every assignment of labels to sites. For $0\le q\le L$, let
\begin{equation}\label{eq:lagrange}
\ell_q^{(L)}(x)=\prod_{\substack{0\le t\le L\\t\ne q}}\frac{x-t}{q-t}.
\end{equation}
Set $C_q=\sum_v\ell_q^{(M)}(n_v)$ and $P=\prod_{i=0}^{n-1}C_{m_i}$. On total interior occupation at most $M$, $C_q$ counts the sites with occupation $q$. The product is one exactly when all $n$ labels occur once, and zero otherwise. Thus $P$ is the shell projector on these sectors. It is not in general a bounded shell projector on the full Fock space.

Put
\begin{equation}\label{eq:shell-state}
W=P(b_{\one}^\dagger)^M,\qquad
Z=\norm{W\vac}^2=\frac{n!(M!)^2}{\prod_i m_i!}.
\end{equation}
The multinomial expansion gives the same amplitude $M!/\sqrt{\prod_i m_i!}$ on every shell state. $W$ is used inside an accessible polynomial expectation; it is not an added interior preparation or postselection operation.

For $i<j$ define collective receiver and donor selectors
\begin{equation}\label{eq:selectors}
F_i=\sum_v\ell_{m_i+1}^{(M+1)}(n_v),\qquad
G_j=\sum_v\ell_{m_j-1}^{(M+1)}(n_v),
\end{equation}
and
\begin{equation}\label{eq:edge-bits}
\begin{aligned}
K_{ij}&=J^{-1}[G_j,[F_i,H_{\mathsf B}]],\\
E_{ij}&=\frac{P K_{ij}^\dagger K_{ij}P}{(m_i+1)m_j},\\
L_i&=[F_i,b_0^\dagger],\qquad
E_{ri}=\frac{P L_i^\dagger L_iP}{m_i+1}.
\end{aligned}
\end{equation}
Every expression is in $\mathcal A$. The Kerr term commutes with the selectors. On a shell assignment, $K_{ij}$ selects exactly a hop from the vertex carrying $m_j$ to the vertex carrying $m_i$. The receiver and donor then have occupations congruent to one and two modulo three. They identify the changed vertices uniquely, so different shell assignments have orthogonal images. Consequently $E_{ij}$ is the corresponding Boolean edge bit. The analogous creation test $E_{ri}$ reads the root edge even at label $m_0=0$, where an annihilation test would fail. Appendix~\ref{app:algebra} supplies the matrix-element argument.

For example, one assignment of three labels is $(0,3,6)$. The filter $K_{01}$ accepts the change $(0,3,6)\mapsto(1,2,6)$ precisely when the corresponding edge is present; its nonzero matrix element is $\sqrt3$. Squaring and dividing by three gives the Boolean edge value. The shell includes all six assignments, so these occupation labels never become physical addresses (Figure~\ref{fig:shell-decoder}).

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{shell_decoder.pdf}
\caption{How the shell reads one edge. A selected hop changes labels of residue zero into a unique receiver of residue one and donor of residue two. The third label is unchanged. The creation-based root test also works at occupation zero. These are identities inside polynomial expectations; neither shell preparation nor interior postselection is assumed.}\label{fig:shell-decoder}
\end{figure}

For a labelled rooted target $F$, form $D_F$ by multiplying $E_{uv}$ for target edges and $P-E_{uv}$ for target nonedges, over all $n(n+1)/2$ possible pairs, in a fixed order. These factors are commuting Boolean operators on $\mathcal S$. Therefore
\begin{equation}\label{eq:target-indicator}
\Phi_F(G):=Z^{-1}\phi(W^\dagger D_F^\dagger D_FW)
=\begin{cases}
|\Aut_r(F)|/n!,&G\cong_r F,\\
0,&G\not\cong_r F.
\end{cases}
\end{equation}
The nonzero numerator counts shell assignments whose labelled adjacency is exactly $F$. Lemma~\ref{lem:tag} makes this a finite root-response expression. For two graphs with equal calibration data, all its coefficients and recipes are common. Taking $F$ to be a labelled copy of the first graph forces the second to be root-isomorphic. For an explicit, potentially enormous reconstruction, one can instead enumerate rooted labelled targets on the known vertex set and retain those with nonzero $\Phi_F$. All retained targets lie in the same rooted-isomorphism class. The use of the first graph as a target is the shorter proof of uniqueness; it is not an extra measurement oracle. The case $N=1$ is immediate; for $N=2$ the shell is vacuum and the creation-based root test still applies.

\section{Bounded observations}\label{sec:bridge}
The polynomial proof is not complete until its words are linked to the stipulated experiment. In particular, a physical coherent drive has no hard particle cap. Rigorous state and Hamiltonian truncation are established tools~\cite{tong2022}; weighted regularity and Galerkin approximation have a substantial quantum-control literature~\cite{boussaid2013weak,boussaid2013energy}. Bosonic finite-difference learning with coherent probes and heterodyne measurements is also explicit in the current work of M\"obus and collaborators~\cite{mobus2026}. We use these ideas for a specific bounded root readout and a total-number cutoff.

Let $P_Q=\one_{\mathcal N\le Q}$, and let the finite dynamics use $P_QA_jP_Q$ on $\operatorname{ran}P_Q$. Denote by $f_{G,w,O}(t_1,\ldots,t_m)$ the uncapped output for chronological settings $w=(k_1,\ldots,k_m)$ and $O=q_B$ or $p_B$; the earliest setting is $k_1$. Let $f^Q$ be the output of the compressed dynamics. For a general finite coherent history put $F=\int|\beta(t)|\,dt$.

On occupations $0,\ldots,Q$, let $\mathsf L_Q$ be the symmetric Jacobi matrix with entries $(\mathsf L_Q)_{s+1,s}=\sqrt{s+1}$. Define
\begin{equation}\label{eq:envelopes}
\begin{aligned}
\mathcal B_Q(F)&=e^{2F^2}-(e^{2F\mathsf L_Q})_{00},\\
\mathcal E_{Q,B}(F)&=\frac{\mathcal B_Q'(F)}{4\sqrt B}.
\end{aligned}
\end{equation}
The exponential here is a positive auxiliary path sum, not a physical state or a leakage probability.

\begin{proposition}[Bounded coherence cutoff]\label{prop:coherence-cutoff}
For either readout in \eqref{eq:readouts},
\begin{equation}\label{eq:coherence-bound}
|f_{G,w,O}-f^Q_{G,w,O}|\le\mathcal E_{Q,B}(F)
\le\frac{2^Q F^{2Q+1}e^{2F^2}}{\sqrt B\,Q!}.
\end{equation}
The leading term is
\begin{equation}\label{eq:coherence-onset}
\mathcal E_{Q,B}(F)=
\frac{2^{2Q}(Q+1)!}{\sqrt B(2Q+1)!}F^{2Q+1}+O(F^{2Q+3}).
\end{equation}
\end{proposition}

The proof expands only the root drive in the interaction picture, treating the number-preserving drift exactly. Each drive insertion changes total occupation by one. The terminal readout inserts one additional number-changing edge in the paired bra and ket paths. Paths remaining below the cap cancel before absolute values are taken. Summing the escaped paths, including paths that return, gives \eqref{eq:envelopes}. Appendix~\ref{app:analytic} proves the estimate and identifies the physical self-adjoint evolution with the cutoff limit. Strong convergence alone is not used to differentiate that limit.

For $h>0$, the rectangular difference
\begin{equation}\label{eq:rectangular}
\mathcal D_{w,h}f=h^{-m}\sum_{\epsilon\in\{0,1\}^m}
 (-1)^{m-|\epsilon|}f(h\epsilon)
\end{equation}
uses only allowed nonnegative durations. Let $d(w)$ count the driven letters $1,2$, and choose a common finite setting-norm bound
\begin{equation}\label{eq:lambda}
\Lambda_Q=J\Delta_GQ+\frac U2Q(Q-1)+2J(Q+1),
\end{equation}
where $\Delta_G$ is the maximum degree; $N-1$ is a known uniform replacement. Finite-dimensional calculus gives
\begin{equation}\label{eq:transfer}
\begin{aligned}
|\mathcal D_{w,h}f-j^Q_{G,w,O}|
&\le mh(2\Lambda_Q)^{m+1}\\
&\quad+2^mh^{-m}\mathcal E_{Q,B}(Jd(w)h).
\end{aligned}
\end{equation}
Here the literal finite physical jet is
\begin{equation}\label{eq:physical-jet}
j^Q_{G,w,O}=i^m\bra{\vac}
\ad_{P_QA_{k_1}P_Q}\cdots\ad_{P_QA_{k_m}P_Q}(P_QOP_Q)
\ket{\vac}.
\end{equation}
The first chronological letter is outermost. Equivalently, using the $K_j$, the prefactor is $(iJ)^m$. There is no factorial divisor because each separate interval duration is differentiated once.

The limit holds the finite cap fixed while the positive step $h$ shrinks. At fixed $Q\ge\lceil m/2\rceil$, the right side of \eqref{eq:transfer} tends to zero: its second term is $O(h^{2Q+1-m})$. A closed scalar vacuum path with $m$ generator letters and one charge-one readout cannot cross $Q$ below that order. Thus the finite coefficient is stable at these caps. To recover the polynomial output $a$ itself, $B\ge m+1$ is a simple sufficient readout cutoff. For example, the safe choice $Q,B\ge m+1$ gives the explicit normalization
\begin{equation}\label{eq:measured-word}
\begin{aligned}
&\frac{\sqrt B}{(iJ)^m}\bigl(j^Q_{G,w,q_B}+i j^Q_{G,w,p_B}\bigr)\\
&\qquad=\bra{\vac}\ad_{K_{k_1}}\cdots\ad_{K_{k_m}}(a)\ket{\vac}.
\end{aligned}
\end{equation}
A compiled tag is a common finite linear combination of these responses, with the minus sign in \eqref{eq:tag-readout}. The safe rule $Q,B\ge m+1$ suffices for each response word of length $m$. The exact, more conservative recipe-dependent convention used in the accepted formal endpoint is recorded in Appendix~\ref{app:analytic}; it does not change this physical interpretation.

If two physical signals agree, every finite difference \eqref{eq:rectangular} agrees. Its limit gives equal finite jets, and hence equal calibration moments and target responses in Section~\ref{sec:algebra}. This proves Theorem~\ref{thm:identification}. The argument establishes the needed equality transfer without asserting that an arbitrary rectangular-difference limit proves recursively defined mixed differentiability of the uncapped trajectory.

The proof also has a finite-duration consequence already contained in the construction. If one real finite jet differs by $\delta>0$, choose $h$ so the two errors in \eqref{eq:transfer} sum to at most $\delta/2$. The normalized statistic
\begin{equation}\label{eq:finite-statistic}
S_h=2^{-m}\sum_\epsilon(-1)^{m-|\epsilon|}f(h\epsilon)
\end{equation}
has $|S_h|\le1$ and separates the models by at least $\delta h^m/2^{m+1}$. It uses at most $2^m$ vacuum-reset histories. This converts exact information into finite positive durations, but its very small possible gap remains a precision requirement.

\section{Low-excitation limits}\label{sec:cones}
\begin{table*}[tb]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.19\textwidth}p{0.24\textwidth}X@{}}
\toprule
Result & Data or auxiliary object & Precise conclusion and boundary\\
\midrule
Theorem~\ref{thm:identification} & Vacuum-started, phase-referenced root signals & Exact topology at known $N,J,U>0$; no physical number cap or finite-precision efficiency guarantee.\\
Theorem~\ref{thm:three} & Root process dynamically compressed to total number $\le3$ & Equal-parameter strongly regular cones have isometric controlled processes; the cap is mathematical.\\
Equation~\eqref{eq:degree-obstruction} & Uncapped weak-drive coefficients; readout number charge $\delta$ & Coefficients of degree $m$ agree when $m+|\delta|<8$; this does not imply equality at a finite drive.\\
Section~\ref{sec:four-witness} & All-root four-particle return moments & A concrete rook--Shrikhande witness, accessible algebraically from root responses; no added Fock preparation or universal four-particle completeness.\\
Section~\ref{sec:count-bound} & One terminal root photon count per vacuum-reset trial & $\operatorname{TV}\le\mathcal B_3(F)$ and necessary $\Omega(F^{-8})$ trials for fixed error; phase-sensitive readout is outside this lower bound.\\
\bottomrule
\end{tabularx}
\caption{The information hierarchy. Exact identification, a capped process, weak-drive coefficients, and photon-count statistics are different claims.}\label{tab:result-data}
\end{table*}

The reconstruction theorem does not make low-excitation identification easy. A useful family is the cone $C(X)$ obtained by adjoining a root to every vertex of a strongly regular graph $X$. Write its parameters as $(n,d,\lambda,\mu)$, with $0<d<n-1$. Its adjacency matrix obeys
\begin{equation}\label{eq:srg}
A\one=d\one,\qquad
A^2=(d-\mu)I+(\lambda-\mu)A+\mu\one\one^{\mathsf T}.
\end{equation}
The base need not be connected, because the cone is connected.

Two controls help explain the role of the interior interaction. From zero initial field, the deterministic classical cone equations close on the root amplitude and one common base amplitude, so their root response depends only on $n,d$, at every drive strength. In the quantum model with Kerr interaction only at the root, the one-particle subspace generated from the root and its orthogonal complement remain decoupled even under root nonlinear interventions. On a regular cone that accessible subspace has dimension two. Thus interior Kerr interactions, rather than a nonlinear root alone, are essential to the reconstruction mechanism. Appendix~\ref{app:cone} gives both retained control arguments; neither excludes classical experiments with additional interior initial information or fluctuations.

\begin{theorem}[Common process through three excitations]\label{thm:three}
Cones over any two strongly regular bases with the same parameters have isometric vacuum-generated root processes at total-number cap three. The isometry intertwines hopping, onsite Kerr evolution, admissible root creation and annihilation, and all root matrix-unit readouts compressed to these sectors. Sector dimension bounds are $1,2,5,12$, for at most twenty coordinates in total.
\end{theorem}

This is a controlled-process statement at a mathematical cap, stronger than agreement of one return amplitude. It is also compatible with graph automorphisms and dependent spanning lists. In the creation-polynomial representation, let $x_i=a_i^\dagger$, $y=Ax$, and $b=\sum_i x_i$. The interior degree-three list is
\begin{equation}\label{eq:cubic-list}
\begin{gathered}
\sum_i x_i^3,\quad \sum_i x_i^2y_i,\quad
\sum_i x_i y_i^2,\quad \sum_i y_i^3,\\
b\sum_i x_i^2,\quad b\sum_i x_i y_i,\quad b^3.
\end{gathered}
\end{equation}
Equation~\eqref{eq:srg} closes the hopping and collision actions. The Fock metric is $\ip{x^{\boldsymbol m}}{x^{\boldsymbol m}}=\prod_i m_i!$, not the Euclidean metric on displayed coefficients. A parameter-only Gram matrix gives the same nullspace in both graphs, so matching the lists defines a genuine isometry even when they are dependent. The complete action and Gram formulas, including the root extension, are in Appendix~\ref{app:cone}.

For the uncapped experiment, scale a fixed root waveform by a real $\varepsilon$. If a bounded root readout changes number by $\delta$, its coefficient of drive degree $m$ is common whenever
\begin{equation}\label{eq:degree-obstruction}
m+|\delta|<8.
\end{equation}
A paired history reaching four excitations needs at least $8-|\delta|$ drive insertions to close with that readout. Figure~\ref{fig:escaped-paths} illustrates the edge count for diagonal and charge-one readouts. Thus diagonal readouts agree through degree seven. A finite coherent drive still contains higher sectors, and need not be exactly indistinguishable.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{escaped_paths.pdf}
\caption{Returned excursions matter. Each auxiliary closed number path shown reaches excitation four and returns to vacuum. A diagonal readout requires eight drive insertions; a charge-one readout can supply one of the eight edges, leaving seven drive insertions. The diagrams represent absolute majorants of paired bra--ket terms, not physical trajectories or probabilities.}\label{fig:escaped-paths}
\end{figure}

\subsection{A concrete escape at four excitations}\label{sec:four-witness}
For the cone over the $4\times4$ rook graph and the cone over the Shrikhande graph, both bases have parameters $(16,6,2,2)$ but are nonisomorphic. Let $\ket{4_r}=(a_r^\dagger)^4\ket{\vac}/\sqrt{24}$ and $\mu_\ell=\bra{4_r}H_G^\ell\ket{4_r}$. The retained exact integer-polynomial certificate gives, rook minus Shrikhande,
\begin{equation}\label{eq:rook-witness}
\begin{aligned}
\Delta\mu_\ell&=0\quad(0\le\ell<20),\\
\Delta\mu_{20}&=1{,}233{,}251{,}205{,}120\,J^{14}U^6.
\end{aligned}
\end{equation}
The graphs and interaction-based graph tests predate this work~\cite{gamble2010}; the certificate concerns this specific all-root return. It combines with Theorem~\ref{thm:three} to give a three-versus-four excitation threshold in the stated root-history sense. Order twenty is the first unequal moment for this specified all-root return; it is not asserted minimal over all multitime controls. Four excitations are not claimed to identify arbitrary graphs.

The broader retained computer-assisted identity explains the coefficient: for same-parameter strongly regular bases,
\begin{equation}\label{eq:clique-witness}
\Delta\mu_{20}=154{,}156{,}400{,}640\,J^{14}U^6\Delta c_4,
\end{equation}
where $c_4$ counts unlabelled base four-cliques; all lower moments agree. The rook and Shrikhande counts are eight and zero. Appendix~\ref{app:four} states the finite symbolic certificate and its proof boundary. Neither \eqref{eq:rook-witness} nor \eqref{eq:clique-witness} adds a physical Fock-state preparation to the model. Their link to the observation model is the identity
\begin{equation}\label{eq:four-return-response}
4!\,\mu_\ell=\bra{\vac}[a^4,\ad_{H_G}^{\ell}((a^\dagger)^4)]\ket{\vac}.
\end{equation}
Indeed $H_G\vac=0$ and $a^4\vac=0$. Root polynomial generation and Jacobi expansion express the right side in the observed response-word family. Thus these returns are algebraic witnesses without an added Fock-state preparation. The index $\ell$ counts drift moments, separately from drive-amplitude order and the derivative order of a compiled physical recipe.

\subsection{A photon-counting obstruction}\label{sec:count-bound}
For the same cone pairs, the entire terminal root-count distribution satisfies
\begin{equation}\label{eq:count-tv}
\TV(p_G^{\rm count},p_{G'}^{\rm count})
\le\epsilon_3(F):=\min\{1,\mathcal B_3(F)\},
\end{equation}
where
\begin{equation}\label{eq:count-onset}
\mathcal B_3(F)=\frac{16}{105}F^8+O(F^{10}).
\end{equation}
For a bounded number-preserving observable, the escaped bra and ket paths join at the same total number. Their positive sum is $\mathcal B_Q$. Centering a count-event projector gives single-model count distance at most $\mathcal B_Q/2$ from the dynamically capped process. The two cones share that process at $Q=3$, proving \eqref{eq:count-tv}. This argument counts outgoing and returning paths rather than only final leakage.

If $s$ trials each reset to vacuum, each drive area is at most $F$, and each trial ends in one root-count measurement, even adaptive waveform selection has equal-prior decision error at least
\begin{equation}\label{eq:count-error}
P_{\rm err}\ge\tfrac12(1-\epsilon_3(F))^s.
\end{equation}
While coupled count histories agree, the same adaptive rule chooses the same waveform; maximal coupling retains agreement with conditional probability at least $1-\epsilon_3(F)$. The usual binary-testing relation then gives \eqref{eq:count-error}. In particular, a fixed error target below one half requires $\Omega(F^{-8})$ trials as $F\downarrow0$.

At $F=0.1$, the retained outward bound $\mathcal B_3(F)\le1.538100316551997\times10^{-9}$ requires more than $1.49$ billion trials to reach error at most $5\%$ within this terminal-count model. Appendix~\ref{app:counting} records the exact conservative integer exclusion. This is a necessary bound, not a sufficient budget. It does not apply to arbitrary coherent root readout, nonvacuum preparation, or intermediate measurement. An independently uniform unrecorded phase in each trial reduces terminal root states to number-diagonal states only when no correlated phase reference is retained; an unknown fixed phase does not have that effect.

\section{Resources and open questions}\label{sec:resources}
The occupation shell in \eqref{eq:shell-size} is quadratic in $n$, but the full root recipe includes many additional polynomial operations. Counting primitive generator occurrences gives the constructive upper bound
\begin{equation}\label{eq:order-bound}
d_{n,R}=O(n^6 3^{R-1}).
\end{equation}
Appendix~\ref{app:algebra} gives the complete recurrence. The support word has length $\ell_k=24\,3^k-16$; tagging one interior leaf, rather than every intermediate bracket, gives a collective tag length $24(2n-1)3^{R-1}-16n+11$. The rest of the shell construction is polynomial in $n$ and this length.

\begin{table}[tb]
\centering\small
\begin{tabular}{@{}rrr@{}}
\toprule
$N$ & Shell occupation $M$ & Order bound, rounded up\\
\midrule
3 & 3 & $5.92\times10^5$\\
5 & 18 & $2.90\times10^8$\\
9 & 84 & $1.36\times10^{12}$\\
17 & 360 & $5.29\times10^{17}$\\
\bottomrule
\end{tabular}
\caption{Two different resources in the same construction. The shell occupation is an algebraic device; the derivative order at $R=n$ is a conservative sufficient bound, rounded upward here. The companion CSV records exact values. Neither column is a necessary or measured experimental cost.}\label{tab:resources}
\end{table}

For $R=O(\log n)$, \eqref{eq:order-bound} is polynomial in $n$. The word count, coefficient amplification, required precision, sample count, and reconstruction time do not thereby become polynomial. The retained coefficient analysis gives a positive but extremely small separation in a normalized derivative metric. For example, its $N=17$, $U/J=1$ certificate has denominator $16!\,2^{7006586319003340192}$. A decoded shell gap of at least $1/n!$ in \eqref{eq:target-indicator} must not be advertised as a directly measured probability gap. Equation~\eqref{eq:finite-statistic} displays the actual penalty when a derivative is converted to bounded finite-time data.

Several other retained results address different questions. Finite square-pulse protocols for a promised triangular/Chang cone pair achieve rigorously positive bounded-coherence contrasts, including a two-time decision statistic with explicitly quantified gain and phase uncertainty. Higher four-particle moments reveal wheel and further small-pattern information and separate a specified ten-graph catalogue. A complementary weighted-domain estimate controls long finite drives with observable cutoff error of order $Q^{-7/2}$. These are preserved in the companion deferred-findings note, with the exact conditions and source proofs. They do not simplify the universal reconstruction argument, prove general fixed-four-particle completeness, or provide practical sample complexity, so their full derivations are kept separate from the present article.

The most direct unresolved scientific issue is useful finite-data identification: a small family of bounded root measurements with controlled conditioning and a realistic calibration, variance, and loss model. The completeness of scalar returns alone is also open. The present results separate these questions from exact identifiability under the explicitly stronger phase-sensitive input-output premise.

\section{Proof status and evidence}\label{sec:verification}
The accompanying Lean~4~\cite{demoura2021lean4} and mathlib~\cite{mathlib2020} development verifies two substantive parts of the argument. First, finite both-quadrature physical recipe data imply rooted isomorphism, including determination of a common normalizer from a finite moment prefix and the target-witness construction. Second, the completed occupation-space construction gives the actual undriven self-adjoint Hamiltonian and
\begin{equation}\label{eq:formal-domain}
D(H_G)=D((\mathcal N+1)^2)
\end{equation}
for finite sites, $J\ge0$, and $U>0$.

The composed uncapped identification theorem is an ordinary mathematical proof using this finite core and the analytic bridge in Appendix~\ref{app:analytic}. Its driven self-adjoint realization, escaped-path bound, and positive-duration transfer are not covered by an end-to-end Lean theorem. The common three-excitation module and photon-counting bound have the written proofs in Appendices~\ref{app:cone} and~\ref{app:counting}; the four-clique identity additionally uses the complete finite symbolic certificate in Appendix~\ref{app:four}. A mathematical proof and a formalized proof are distinct evidence categories.

The accepted formal bundle contains 47 mathematical modules. Its preserved cold execution reports all 47 accepted with zero case reuse; 843 requested ordinary axiom-audit outputs contain only the standard foundational axioms. These are audit outputs, not 843 independent scientific theorems. Saved source and compiler-log hashes were checked against successful execution receipts during preparation and independently rechecked in the AI review. No new Lean compilation or clean-machine build was performed. Exact declarations, dependency sources, and the limitations of the saved build records are documented in the companion verification-scope note.

The retained exact computations include CCR identities, shell selectors, module actions and physical Gram matrices, four-particle moments, and positive-path estimates. During the original manuscript preparation, the resource generator, charge-one envelope checks, and complete universal four-clique symbolic generator were replayed; their seven JSON outputs matched the saved files byte for byte. The revision records its own smaller checks separately. This is reproducible computational evidence for the stated finite calculations; it does not independently verify every infinite-dimensional argument.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Algebraic reconstruction and response-order bookkeeping}
\label{app:algebra}

This appendix completes the identities used in Section~\ref{sec:algebra}.
All products and commutators are polynomial operators on finite occupation
support. Algebraic membership in $\mathcal A$ supplies a root-response
expression by Lemma~\ref{lem:tag}; it does not supply an independently
switchable Hamiltonian or a new physical preparation.

\subsection{The cubic transfer and collective onsite polynomials}

For a real interior vector $w$, write
$C_w=\sum_v w_v a_v^\dagger a_v^2$.
The canonical commutation relations give
\begin{align}
 [b_w,H_{\mathsf B}]&=Jb_{Aw}+UC_w,\label{alg:weighted-first}\\
 P_w&=\sum_v w_v^2a_v^2,\qquad Q_w=b_{w^{\odot3}},\nonumber\\
 [P_w^\dagger,F_w]
 &=-2Jb_{w^{\odot2}\odot Aw}^\dagger
       -4UC_{w^{\odot3}}^\dagger-2Ub_{w^{\odot3}}^\dagger.
       \label{alg:weighted-cancellation}
\end{align}
Adding $4[Q_w,H_{\mathsf B}]^\dagger+2UQ_w^\dagger$ cancels the
nonlinear and remaining onsite terms in
\eqref{alg:weighted-cancellation}. Division by $2J$ and adjunction give
\eqref{eq:cubic-building}. This uses no separate access to $b_{Aw}$.
The positive schedule \eqref{eq:positive-schedule} then propagates support
without cancellation. Its simple size estimate
\begin{equation}\label{alg:weight-size}
 B_k^{\rm wt}\le (3n)^{(3^k-1)/2}
\end{equation}
follows from $B_{k+1}^{\rm wt}\le3n(B_k^{\rm wt})^3$.
This growth makes explicit why a shorter response word need not have
moderate coefficients.

Once $b_{\one}$ is obtained, put
\begin{align}
 P_{\one}&=U^{-1}[b_{\one},[b_{\one},H_{\mathsf B}]]
               =\sum_v a_v^2,\\
 \widetilde N&=\tfrac14[P_{\one},P_{\one}^\dagger]
               =\sum_v n_v+n/2,\\
 F_{\one}^{\rm col}&=-[\widetilde N,[b_{\one},H_{\mathsf B}]],\\
 C_{\one}^\dagger
   &=-\frac{[P_{\one}^\dagger,F_{\one}^{\rm col}]
                    +2(F_{\one}^{\rm col})^\dagger}{2U}
                    -b_{\one}^\dagger
     =\sum_v(a_v^\dagger)^2a_v.\label{alg:collective-cubic}
\end{align}
Here the number commutator selects the charge-minus-one part, and the
displayed combination cancels the unknown linear hopping contribution.
It is not legitimate simply to drop that contribution.
For $S_p=\sum_v a_v^p$,
\begin{equation}\label{alg:collective-powers}
 [S_p,C_{\one}]=pS_{p+1}.
\end{equation}
Taking adjoints gives all pure creation sums. In
$[S_{q+1},S_{p+1}^\dagger]$, operators on different sites commute; the
leading normally ordered term is
$(p+1)(q+1)\sum_v(a_v^\dagger)^p a_v^q$.
All other terms have smaller total degree. Induction therefore yields
every such collective monomial and, in particular, every
$\sum_v f(n_v)$ used in the shell construction.

\subsection{The sector-restricted edge tests}

Let $\sigma$ assign the labels $m_i=3i$ to the interior sites, and denote
the corresponding normalized occupation vector by $|\sigma\rangle$.
On total occupation at most $M$, each $C_q$ in Section~\ref{sec:algebra}
counts how many sites have occupation $q$. A product containing every
one of the $n$ distinct labels can be nonzero only when each label occurs
exactly once. It then equals one. Thus $P$ acts as the shell projector on
these sectors; it is not in general a bounded shell projector outside them.

For any occupation-diagonal $F,G$ and number states $|s\rangle,|t\rangle$,
\begin{equation}\label{alg:filtered-matrix-element}
 \langle t|[G,[F,H_{\mathsf B}]]|s\rangle
 =(G(t)-G(s))(F(t)-F(s))
                       \langle t|H_{\mathsf B}|s\rangle.
\end{equation}
On a shell vector, every occupation is divisible by three, so
$F_i(\sigma)=G_j(\sigma)=0$.
A single hop creates one receiver with occupation congruent to one and
one donor with occupation congruent to two modulo three. For the
selectors in \eqref{eq:selectors}, both factors in
\eqref{alg:filtered-matrix-element} equal one precisely for a hop from
the site bearing $m_j$ to the site bearing $m_i$.
The hopping matrix element is
$J\sqrt{(m_i+1)m_j}$ when that edge exists and is zero otherwise.
The Kerr contribution is diagonal and has zero filtered matrix element.
Since $i<j$, the donor label is positive.

The two residue classes identify the receiver and donor uniquely in the
resulting state. Reversing their occupation changes recovers the entire
original assignment. Consequently different shell assignments cannot
produce the same image under $K_{ij}$. Its image vectors are orthogonal,
and
\begin{equation}\label{alg:edge-eigenvalue}
 E_{ij}|\sigma\rangle
 =A_{\sigma(i),\sigma(j)}|\sigma\rangle.
\end{equation}
Here $\sigma(i)$ denotes the site bearing label $m_i$.

Similarly, $L_i=[F_i,b_0^\dagger]$ creates at the site with label $m_i$
exactly when that site is a root neighbor. Its matrix element is
$\sqrt{m_i+1}$. The single receiver with residue one determines its
preimage, so
\begin{equation}\label{alg:root-edge-eigenvalue}
 E_{ri}|\sigma\rangle
 =\one_{\{r,\sigma(i)\}\in E(G)}|\sigma\rangle.
\end{equation}
The use of creation is essential at $m_0=0$. The temporary state has
total occupation $M+1$, which explains the interpolation cutoff in the
definition of $F_i$. No claim that the polynomial $P$ is a global
projector enters either argument.

Equations~\eqref{alg:edge-eigenvalue}--\eqref{alg:root-edge-eigenvalue}
also show that all factors preserve the shell and commute there.
The target product $D_F$ therefore selects exactly the assignments
realizing the rooted labelled target. The vector $W\Omega$ has equal
amplitude $M!/\sqrt{\prod_i m_i!}$ on all $n!$ assignments.
If $G\cong_r F$, their number is $|\Aut_r(F)|$; otherwise it is zero.
This proves \eqref{eq:target-indicator}, with its stated normalization.

\subsection{An explicit conservative order bound}

We record the retained recurrence so that the order statement is
checkable without interpreting an auxiliary shell occupation as an
experimental cost. Length counts primitive occurrences of
$H_G,a,a^\dagger$ in a Lie monomial, with a maximum over its summands.
Scalar coefficients do not contribute to this length.
The extracted interior blocks have bounds
$\deg b_0\le8$ and $\deg H_{\mathsf B}\le16$.
The cubic transfer gives
\begin{equation}\label{alg:unmarked-degree}
 \ell_0=8,\qquad \ell_{k+1}=3\ell_k+32,
 \qquad \ell_k=24\,3^k-16.
\end{equation}
Every nonzero interior Lie monomial used in the support and calibration
steps contains a $b_0$ or $b_0^\dagger$ leaf. Replace one such leaf by
its $a$-tagged version. Because the root operator commutes with every
other \emph{interior block}, it passes up the bracket tree and yields
the tagged monomial. The replacement increases primitive length by at
most $19-8=11$. This commutation is used before substituting the blocks'
root-generator expressions; it does not assume $[a,H_G]=0$.

The Hadamard triple in \eqref{eq:hadamard} costs the sum of its three
input lengths plus sixteen. An odd power of order $2j+1$ therefore
has unmarked length at most $(2j+1)\ell_{R-1}+16j$.
The collective tag and the complete calibration prefix have the bounds
\begin{align}
 x&=(2n-1)\ell_{R-1}+16(n-1)+11
        =24(2n-1)3^{R-1}-16n+11,\label{alg:collective-degree}\\
 d_{\rm cal}&=2n\ell_{R-1}+16(n-1)+20.\label{alg:calibration-degree}
\end{align}
The final measured $a$ is an output, not an extra segment, so converting
its tag to a vacuum functional does not add one duration derivative.

The constants in the remaining recurrence can be checked from the root-tag rules. If $\tau(X)$ bounds the primitive length of a tag $aX$, then
\begin{align*}
\tau(X^\dagger)&\le\tau(X)+9, &
\tau(XY)&\le\tau(X)+\tau(Y)+17, &
\tau([H_{\mathsf B},X])&\le\tau(X)+16.
\end{align*}
For example, $a^2X=-[C_r,aX]$, $a^\dagger Y=-[(a^\dagger)^2,aY]/2$, and $n_rY=-[C_r^\dagger,aY]/2$ inserted into \eqref{eq:tag-product} give the product rule. Because the selectors commute, the polynomial identity $K_{ij}^\dagger=K_{ij}$ holds on the common core. Its edge bit needs no additional adjoint conversion; $L_i$ does, accounting for the constants $51$ and $60$ in the two edge bounds below.

For completeness, the following are the unchanged downstream scalar
bookkeeping variables; they are bounds on expression lengths, not
additional physical operators:
\begin{align}
 c&=7x+193,& s(d)&=2x+2d(c+17)+26,\\
 p&=n s(M)+17(n-1),& f&=s(M+1),\\
 k&=2f+33,& \ell&=f+36,\\
 e_{\rm int}&=2p+2k+51,&e_{\rm root}&=2p+2\ell+60,\\
 e&=\max\{e_{\rm int},e_{\rm root}\},&
 b_{\rm bits}&=n(n+1)/2,\\
 t&=b_{\rm bits}e+17(b_{\rm bits}-1),&
 w&=p+M(x+26),\\
 d_{\rm tail}&=2w+2t+78,&
 d_{n,R}&=\max\{d_{\rm cal},d_{\rm tail}\}.
 \label{alg:complete-resource-recurrence}
\end{align}
They respectively bound collective cubic generation, onsite functions,
the projector, selectors, filtered hopping and creation, edge bits, the
target product, and the state polynomial. In particular,
$s(M)=O(n^2x)$, $p,e=O(n^3x)$, and $t=O(n^5x)$.
Since $x=O(n3^{R-1})$, these formulas prove
$d_{n,R}=O(n^6 3^{R-1})$ and reproduce Table~\ref{tab:resources}.
They apply for $n\ge1$ and $1\le R\le n$; $R=n$ is always sufficient.
Their constants are deliberately conservative. Coefficient magnitude,
number of expanded words, and finite-data conditioning require separate
analysis and are not bounded by the response order alone.

% Editorial reconstruction of retained analytic arguments only.
% Parent manuscript supplies the lemma, proposition, and corollary environments.
% No additional package beyond the manuscript's standard mathematical setup is used.
\section{From uncapped observations to finite physical data}
\label{app:analytic}

This appendix proves the analytic passage from the uncapped root signals to
finite dynamically compressed data.  The proof uses bounded root readouts
and a vacuum drive expansion with an explicit remainder.  In particular,
it does not obtain derivatives by differentiating a truncation limit.

\subsection{Occupation space, domains, and compressed dynamics}

Let $G$ be a finite simple graph with $N\geq 1$ sites and distinguished root
$r$.  Write $\Delta_G$ for its maximum degree.  On
\[
 \mathcal F_G=\bigoplus_{k=0}^{\infty}
                   \operatorname{Sym}^k(\mathbb C^N)
\]
let $\mathcal N$ be total particle number, $W=\mathcal N+1$, $\Omega$ the
normalized vacuum, and $\Pi_k$ the exact-number-$k$ projection.  The subspace
$\mathcal D_{\mathrm{fin}}$ of finite occupation support is the algebraic
direct sum of these finite-dimensional sectors.  For $Q\geq 0$ set
$P_Q=\sum_{k=0}^Q\Pi_k$.

For common known $J,U>0$, the drift on this core is
\begin{equation}\label{ana:drift}
 H_G=J\sum_{\{u,v\}\in E(G)}
       (a_u^\dagger a_v+a_v^\dagger a_u)
       +\frac U2\sum_v n_v(n_v-1).
\end{equation}
Put $a=a_r$ and, for a constant complex amplitude $\beta$, write
\begin{equation}\label{ana:driven-setting}
 V_\beta=\beta a^\dagger+\overline\beta a,
 \qquad A(\beta)=H_G+V_\beta.
\end{equation}
The three settings used in the identification argument are
$A_0=A(0)=H_G$, $A_1=A(J)=H_G+J(a+a^\dagger)$, and
$A_2=A(iJ)=H_G+iJ(a^\dagger-a)$.

\begin{lemma}[Concrete self-adjoint realization]\label{lem:realization}
The drift and every constant driven setting have unique self-adjoint
closures from $\mathcal D_{\mathrm{fin}}$, with domain
\begin{equation}\label{ana:domain}
 D(H_G)=D(A(\beta))=D(W^2).
\end{equation}
For each fixed $\beta$, the compressed dynamics on $P_Q\mathcal F_G$
converge strongly, on vacuum and on any fixed initial vector of finite
occupation support, to the corresponding full dynamics as $Q\to\infty$.
The same conclusion holds for a fixed finite concatenation of constant
settings.
\end{lemma}

\begin{proof}
The hopping term on the $k$-particle sector is the second quantization of
the one-particle adjacency matrix, whose norm is at most $\Delta_G$.
Moreover,
$k^2/N\leq\sum_v n_v^2\leq k^2$ on that sector.  Consequently its finite
Hermitian drift matrix $H_{G,k}$ obeys
\begin{equation}\label{ana:sector-bounds}
\begin{aligned}
 H_{G,k}&\geq (\alpha k^2-bk)I,\\
 \|H_{G,k}\|&\leq J\Delta_G k+\frac U2k(k-1),
 \qquad
 \alpha=\frac{U}{2N},\quad b=\frac U2+J\Delta_G.
\end{aligned}
\end{equation}
Choose
\begin{equation}\label{ana:coercivity-constants}
 \gamma=\frac{b^2}{2\alpha}+\frac\alpha2+1,
 \qquad c=\frac\alpha4.
\end{equation}
Completion of the square, followed by
$(k+1)^2\leq2k^2+2$, gives
\begin{equation}\label{ana:shifted-coercivity}
 H_{G,k}+\gamma I\geq\bigl(c(k+1)^2+1\bigr)I.
\end{equation}
The direct sum of the matrices $H_{G,k}$ is self-adjoint on its maximal
square-summability domain.  The upper bound in
\eqref{ana:sector-bounds} and the lower bound in
\eqref{ana:shifted-coercivity} identify this domain with $D(W^2)$.
In particular,
\begin{equation}\label{ana:graph-bound}
 \|W^2\psi\|\leq c^{-1}\|(H_G+\gamma)\psi\|.
\end{equation}
This norm inequality follows sector by sector because $W$ is scalar on
each sector.  It does not square an inequality between noncommuting
operators.  Truncation by $P_Q$ converges in the graph norm and proves that
$\mathcal D_{\mathrm{fin}}$ is a core.

The normalized occupation coefficients give
\begin{equation}\label{ana:ladder-bound}
 \|a\psi\|\leq\|\mathcal N^{1/2}\psi\|,
 \qquad
 \|a^\dagger\psi\|\leq\|W^{1/2}\psi\|.
\end{equation}
Finite occupation truncations extend these inequalities to
$D(W^{1/2})$ and show that the two ladders pair as adjoints there.
For each $\varepsilon>0$, the scalar inequality
$x^{1/2}\leq\varepsilon x^2+C_\varepsilon$ for $x\geq1$, together with
\eqref{ana:graph-bound}, implies
\begin{equation}\label{ana:relative-bound}
 \|V_\beta\psi\|\leq
       \eta\|H_G\psi\|+C_{\eta,\beta}\|\psi\|
 \quad\text{for every }\eta>0.
\end{equation}
Thus $V_\beta$ is symmetric and infinitesimally $H_G$-bounded.
For clarity, the standard Kato--Rellich argument can be made directly:
fix $\eta<1$ and choose $\rho$ sufficiently large that
\[
 \|V_\beta(H_G\pm i\rho)^{-1}\|
       \leq\eta+C_{\eta,\beta}/\rho<1.
\]
Both $A(\beta)\pm i\rho$ are then onto by the Neumann-series factorization.
The relative bound also gives equivalence of the $A(\beta)$ and $H_G$
graph norms.  Hence $A(\beta)$ is closed and symmetric on $D(H_G)$,
self-adjoint there, and has the same finite-support core.

To compare caps on a common Hilbert space, define
\begin{equation}\label{ana:extended-cap}
 \widetilde A_{\beta,Q}=H_G+P_QV_\beta P_Q.
\end{equation}
Its perturbation is bounded and finite rank, so it is self-adjoint on
$D(H_G)$.  Its restriction to $P_Q\mathcal F_G$ is precisely the
compressed setting $P_QA(\beta) P_Q$.  For each
$\phi\in\mathcal D_{\mathrm{fin}}$,
$\widetilde A_{\beta,Q}\phi=A(\beta)\phi$ once $Q$ is sufficiently large.
On the dense set $(A(\beta)-i)\mathcal D_{\mathrm{fin}}$ this gives
\begin{equation}\label{ana:resolvent-core}
\begin{aligned}
 & (\widetilde A_{\beta,Q}-i)^{-1}(A(\beta)-i)\phi-\phi\\
 &\qquad=(\widetilde A_{\beta,Q}-i)^{-1}
                (A(\beta)-\widetilde A_{\beta,Q})\phi=0
\end{aligned}
\end{equation}
eventually.  Both resolvent norms are at most one.  Density therefore
proves strong resolvent convergence.  The self-adjoint strong-resolvent
convergence theorem gives strong convergence of the unitary groups,
uniformly on compact time intervals.  Their restrictions agree with the
finite compressed dynamics for initial vectors in $P_Q\mathcal F_G$.
Strong convergence of any fixed finite product follows by telescoping
and unitarity.
\end{proof}

\subsection{Bounded coherence readouts and a vacuum drive expansion}

Let $R_B$ project the root occupation onto $0,\ldots,B$, tensored with the
identity on the other modes, where $B\geq1$.  Define
\begin{equation}\label{ana:readouts}
\begin{aligned}
 a_B&=aR_B,&
 q_B&=\frac{a_B+a_B^\dagger}{2\sqrt B},&
 p_B&=\frac{i(a_B^\dagger-a_B)}{2\sqrt B}.
\end{aligned}
\end{equation}
The restriction in $a_B$ concerns the incoming root occupation.  These
operators satisfy
\begin{equation}\label{ana:readout-properties}
\begin{gathered}
 \sqrt B(q_B+i p_B)=a_B,
 \qquad \|q_B\|,\|p_B\|\leq1,\\
 \|\Pi_{k+1}O\Pi_k\|,\ \|\Pi_kO\Pi_{k+1}\|
       \leq\frac{\sqrt{k+1}}{2\sqrt B}
 \quad (O=q_B\text{ or }p_B).
\end{gathered}
\end{equation}
All their other number-sector blocks vanish.  A complete reduced root
state determines these bounded means directly.

For a finite piecewise-constant complex drive $\beta(t)$ on $[0,T]$, write
$U_\beta(T,0)$ for the product of the self-adjoint setting propagators and
put
\begin{equation}\label{ana:drive-area}
 F=\int_0^T|\beta(t)|\,dt.
\end{equation}
Treating $H_G$ exactly in the interaction picture leaves only
$e^{itH_G}V_{\beta(t)}e^{-itH_G}$ to expand.  The free evolution preserves
every number sector.  After $\ell$ drive insertions a vacuum term has
support in $P_\ell\mathcal F_G$; the next insertion has norm at most
$2\sqrt{\ell+1}|\beta(t)|$ on this support.  The norm of the order-$\ell$
Dyson term is consequently bounded by
\begin{equation}\label{ana:vacuum-dyson-majorant}
 \frac{(2F)^\ell}{\sqrt{\ell!}}.
\end{equation}
The series of these bounds converges for every finite $F$, uniformly in
the dynamical cap.  Each fixed-order term agrees with its uncapped
finite-support expression once the cap is large enough.
Lemma~\ref{lem:realization} and dominated summation therefore identify the
sum with the actual uncapped vacuum trajectory.  This justifies the
interaction-picture expansion used below.  It is not an assertion of
entire time analyticity for a Kerr Hamiltonian.

\subsection{A marked charge-one path bound}

Introduce the auxiliary positive oscillator Jacobi matrix $L$, with
$L_{k+1,k}=L_{k,k+1}=\sqrt{k+1}$ for $k\geq0$, and its restriction
$L_Q$ to $0,\ldots,Q$.  Write
\[
 \mu_j=\langle0|L^j|0\rangle,
 \qquad \mu_j^{(Q)}=\langle0|L_Q^j|0\rangle.
\]
On the auxiliary finite-support core, write $L=a_{\mathrm{aux}}+
 a_{\mathrm{aux}}^\dagger$.  The identities
$[a_{\mathrm{aux}},L]=I$ and $a_{\mathrm{aux}}|0\rangle=0$ give
$\mu_{j+1}=j\mu_{j-1}$ for $j\geq1$, with $\mu_0=1$ and $\mu_1=0$.
Hence
\begin{equation}\label{ana:oscillator-moments}
 \mu_{2j}=\frac{(2j)!}{2^j j!},\qquad \mu_{2j+1}=0,
 \qquad \langle0|e^{sL}|0\rangle=e^{s^2/2}.
\end{equation}
The exponential identity follows from the resulting absolutely convergent
scalar series.  These are generating-function identities for positive
number paths; $e^{sL}$ is not an additional physical control.  Define
\begin{equation}\label{ana:path-envelopes}
\begin{aligned}
 \mathcal B_Q(F)
   &=e^{2F^2}-\langle0|e^{2FL_Q}|0\rangle,\\
 \mathcal E_{Q,B}(F)
   &=\frac{\mathcal B_Q'(F)}{4\sqrt B}\\
   &=\frac1{2\sqrt B}\sum_{s=0}^{\infty}
        \frac{(2F)^s}{s!}
        \bigl(\mu_{s+1}-\mu_{s+1}^{(Q)}\bigr).
\end{aligned}
\end{equation}
The derivative in this definition concerns the auxiliary scalar
parameter $F$.

\begin{lemma}[Marked charge-one cutoff bound]\label{lem:marked-bound}
Let $f_{\infty,O}$ be the vacuum expectation of $O=q_B$ or $p_B$ after the
finite drive history above.  Let $f_{Q,O}$ be the corresponding expectation
under the dynamically compressed generators, with the compressed readout
$P_QOP_Q$.  Then
\begin{equation}\label{ana:marked-bound}
 |f_{\infty,O}-f_{Q,O}|\leq\mathcal E_{Q,B}(F).
\end{equation}
All coefficients of $\mathcal E_{Q,B}$ are nonnegative, and
\begin{equation}\label{ana:envelope-onset}
 \mathcal E_{Q,B}(F)
  =\frac{2^{2Q}(Q+1)!}{\sqrt B(2Q+1)!}F^{2Q+1}
        +O(F^{2Q+3})
 \quad(F\to0).
\end{equation}
For every $F\geq0$,
\begin{equation}\label{ana:envelope-tail}
\begin{aligned}
 \mathcal E_{Q,B}(F)
 &\leq\frac F{\sqrt B}\sum_{j=Q}^{\infty}
                         \frac{(2F^2)^j}{j!}\\
 &\leq\frac{2^Q}{\sqrt B\,Q!}
                      F^{2Q+1}e^{2F^2}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Expand the vacuum bra and ket in their interaction-picture drive series
and resolve every intermediate total-number sector.  Conjugation of the
terminal readout by the free evolution preserves both its number charge
and the bounds in \eqref{ana:readout-properties}.  A term with $p$ bra
insertions and $q$ ket insertions has simplex weight at most
$F^{p+q}/(p!q!)$.

Every term whose two paths and central readout stay within $0,\ldots,Q$
is identical in the two dynamics and cancels before a norm estimate is
taken.  Each remaining closed number path visits $Q+1$ or higher and has
one marked readout edge.  Bound every drive edge by the corresponding
entry of $L$ and the marked edge by that entry divided by $2\sqrt B$.
The resulting bound is
\begin{equation}\label{ana:bra-ket-bound}
 \frac1{2\sqrt B}\sum_{p,q\geq0}\frac{F^{p+q}}{p!q!}
       \bigl(\mu_{p+q+1}-\mu_{p+q+1}^{(Q)}\bigr).
\end{equation}
The subtraction removes exactly the number paths that never leave the
cap.  Paths that leave it and return before measurement remain included.
The sum over $p+q=s$ is $2^s/s!$, giving
\eqref{ana:path-envelopes} and \eqref{ana:marked-bound}.
The complete positive majorant, before subtracting retained paths, is
$Fe^{2F^2}/\sqrt B$ by \eqref{ana:oscillator-moments}.  Thus the
rearrangements and cancellations are absolutely justified.

A closed number path must have at least $2Q+2$ edges to visit $Q+1$.
At that length the unique omitted number path is the straight ascent
followed by the straight descent, of weight $(Q+1)!$.
This proves \eqref{ana:envelope-onset}.  Dropping the retained-path
moments for the remaining coefficients and using
\eqref{ana:oscillator-moments} gives the first inequality in
\eqref{ana:envelope-tail}.  The second follows from
\[
 \sum_{j=Q}^{\infty}\frac{x^j}{j!}
       \leq\frac{x^Q}{Q!}e^x\qquad(x\geq0).
\]
\end{proof}

The same path count also identifies a sufficient cap for a scalar
coefficient at zero, without asserting preservation of all intermediate
vectors.
\begin{lemma}[Scalar coefficient cutoff]\label{lem:ana-scalar-cutoff}
For a word of $m$ settings and either readout in
\eqref{ana:readouts}, the vacuum nested-commutator coefficient on
$\mathcal D_{\mathrm{fin}}$ agrees with its compressed counterpart whenever
\begin{equation}\label{ana:scalar-cap}
 Q\geq\lceil m/2\rceil.
\end{equation}
This holds for every fixed $B\geq1$.
\end{lemma}
\begin{proof}
Expand the nested commutator into products of $m$ settings and one
readout.  The drift preserves total number, each drive factor changes it
by one, and the readout adds one further number-changing step.  A vacuum
scalar is a closed path with at most $m+1$ such steps.  An excursion to
$Q+1$ and back would require $2Q+2$ steps, which exceeds $m+1$ under
\eqref{ana:scalar-cap}.  Inserting $P_Q$ between all factors therefore
leaves the scalar unchanged.
\end{proof}

The cutoff is sharp in the worst case for preserving every scalar order
up to a specified maximum.  For one positive-Kerr mode, a constant
$A_1$ setting, and $B\geq Q+1$, the first discrepancy between cap $Q$ and
a cap at least $Q+1$ occurs in the coefficient of order $2Q+1$:
\begin{equation}\label{ana:scalar-sharpness}
 [t^{2Q+1}](f_{Q+1,p_B}-f_{Q,p_B})
   =-\frac{(Q+1)J^{2Q+1}}
            {\sqrt B\,Q!\,(2Q+1)}.
\end{equation}
At this minimum order an escaped closed path uses only drive steps, so
the Kerr term contributes no discrepancy.  To compute the coefficient,
one may therefore use the oscillator identity
$[a_Q,a_Q^\dagger]=I-(Q+1)|Q\rangle\langle Q|$.
It gives
\[
 \frac{d}{dt}\langle p_B\rangle_Q
   =-\frac J{\sqrt B}
       +\frac{J(Q+1)}{\sqrt B}\Pr_Q(Q,t)
\]
for the drive-only cap, with
$\Pr_Q(Q,t)=(Jt)^{2Q}/Q!+O(t^{2Q+1})$.
Integration gives \eqref{ana:scalar-sharpness}; the higher cap has no
boundary correction at that order.  This compares finite-order
coefficients of finite systems and does not require an entire Kerr
series.  It establishes sharpness of the order threshold, not optimality
of the finite-$F$ upper-bound coefficient in
\eqref{ana:envelope-onset}.

\subsection{Nonnegative-duration finite differences}

Let $w=(k_1,\ldots,k_m)$ be a chronological word in the three settings and
write
\begin{equation}\label{ana:word-signal}
\begin{aligned}
 U_w(t)&=e^{-it_mA_{k_m}}\cdots e^{-it_1A_{k_1}},\\
 f_w^O(t)&=\langle\Omega,U_w(t)^*O U_w(t)\Omega\rangle.
\end{aligned}
\end{equation}
Use $f_w^{O,Q}$ for its dynamically compressed version.  The finite
physical-time jet is
\begin{equation}\label{ana:finite-jet}
\begin{aligned}
 j_{w,O}^{(Q)}
   &=(\partial_{t_1}\cdots\partial_{t_m}
                                  f_w^{O,Q})(0)\\
   &=i^m\langle\Omega,
       \operatorname{ad}_{A_{k_1}^{(Q)}}\cdots
       \operatorname{ad}_{A_{k_m}^{(Q)}}(O^{(Q)})
                                                 \Omega\rangle,
\end{aligned}
\end{equation}
where $A_k^{(Q)}=P_QA_kP_Q$, $O^{(Q)}=P_QOP_Q$, and
$\operatorname{ad}_X(Y)=[X,Y]$.  The first chronological letter is the
outermost commutator.  Each interval is differentiated once, so there
is no factorial divisor.

For $h>0$ define the rectangular difference
\begin{equation}\label{ana:rectangular-difference}
 D_{w,h}f=h^{-m}\sum_{\epsilon\in\{0,1\}^m}
       (-1)^{m-|\epsilon|}f(h\epsilon),
 \qquad |\epsilon|=\sum_j\epsilon_j.
\end{equation}
Every duration in this expression is nonnegative.  A zero duration simply
omits that interval.  Let $d(w)$ count the driven letters, namely those
with $k_j\ne0$.  A convenient common upper bound on the finite setting
norms is
\begin{equation}\label{ana:setting-norm-bound}
 \Lambda_Q=J\Delta_G Q+\frac U2Q(Q-1)+2J(Q+1).
\end{equation}

\begin{proposition}[Transfer to finite physical jets]
\label{prop:physical-transfer}
For $m\geq1$, either $O=q_B$ or $p_B$, and $h>0$,
\begin{equation}\label{ana:physical-transfer}
\begin{aligned}
 |D_{w,h}f_w^O-j_{w,O}^{(Q)}|
 &\leq R_{w,Q,B}(h),\\
 R_{w,Q,B}(h)
 &=m h(2\Lambda_Q)^{m+1}\\
 &\quad+2^m h^{-m}\mathcal E_{Q,B}(Jd(w)h).
\end{aligned}
\end{equation}
If $Q\geq\lceil m/2\rceil$, then
\begin{equation}\label{ana:finite-difference-limit}
 \lim_{h\downarrow0}D_{w,h}f_w^O=j_{w,O}^{(Q)}.
\end{equation}
In particular, equality of two uncapped bounded root signals for all
nonnegative duration vectors implies equality of their finite physical
jets at these cutoffs.
\end{proposition}

\begin{proof}
At every corner $h\epsilon$, the drive area is at most $Jd(w)h$.
Lemma~\ref{lem:marked-bound}, summed over the $2^m$ corners, yields
\begin{equation}\label{ana:difference-cap-error}
 |D_{w,h}f_w^O-D_{w,h}f_w^{O,Q}|
       \leq 2^m h^{-m}\mathcal E_{Q,B}(Jd(w)h).
\end{equation}
All finite setting propagators are unitary.  A derivative of a finite
Heisenberg signal inserts a commutator whose operator norm is at most
$2\Lambda_Q$.  Hence every derivative of total order $m+1$ is bounded
by $(2\Lambda_Q)^{m+1}$, using $\|O\|\leq1$.
Repeated application of the fundamental theorem of calculus gives
\[
 D_{w,h}f_w^{O,Q}
 =h^{-m}\int_{[0,h]^m}
         (\partial_{t_1}\cdots\partial_{t_m}f_w^{O,Q})(s)\,ds.
\]
Changing the point $s$ to zero one coordinate at a time therefore bounds
its difference from $j_{w,O}^{(Q)}$ by
$mh(2\Lambda_Q)^{m+1}$.  This proves
\eqref{ana:physical-transfer}.

For fixed $Q,B,w$, \eqref{ana:envelope-tail} makes the second term
$O(h^{2Q+1-m})$.  Under the stated cutoff condition this exponent is at
least one, proving \eqref{ana:finite-difference-limit}.  Equal uncapped
signals give equal rectangular differences for every $h>0$ and hence
equal finite jets.  The conclusion uses equality of limits of measured
values; it does not identify a rectangular-difference limit with a
recursive derivative of an arbitrary function.
\end{proof}

For $m=0$ the vacuum means of both readouts are zero.  If $d(w)=0$, the
drift leaves vacuum fixed and all the signals above are again zero.
Thus these cases require no division by a drive count or any derivative
argument.

For a compiled syntactic recipe $\mathcal R$ whose words have length at most
$\deg_a(\mathcal R)+9$, the sufficient choice
\begin{equation}\label{ana:compiled-safe-cap}
 Q=B=\deg_a(\mathcal R)+10
\end{equation}
satisfies the transfer condition for every word and retains the original
finite-data normalization.  Equality of full reduced root states
supplies equality of each required $q_B,p_B$ signal.  Applying
Proposition~\ref{prop:physical-transfer} to the moment prefix and the
selected target recipe therefore supplies precisely the finite data
used in the rooted-identification argument.  The sharper scalar cutoff
in \eqref{ana:scalar-cap} need not replace
\eqref{ana:compiled-safe-cap} in that argument.

\subsection{A normalized finite-duration witness}

\begin{corollary}[Finite-duration witness]\label{cor:finite-witness}
Suppose two systems have a real finite physical-jet difference of
magnitude $\delta>0$ for one word $w$ of length $m\geq1$ and one of the
bounded quadratures.  Use common cutoffs satisfying
$Q\geq\lceil m/2\rceil$.  For every sufficiently small $h>0$, the statistic
\begin{equation}\label{ana:normalized-statistic}
 S_{w,h}^O=2^{-m}\sum_{\epsilon\in\{0,1\}^m}
       (-1)^{m-|\epsilon|}f_w^O(h\epsilon)
\end{equation}
has absolute value at most one and distinguishes the two systems with
\begin{equation}\label{ana:finite-witness-gap}
 |S_{w,h}^O(G)-S_{w,h}^O(G')|
                  \geq\frac{\delta h^m}{2^{m+1}}>0.
\end{equation}
\end{corollary}

\begin{proof}
For sufficiently small $h$, the two remainders in
\eqref{ana:physical-transfer} have sum at most $\delta/2$.
Thus the two rectangular differences differ in magnitude by at least
$\delta/2$.  Since $S_{w,h}^O=2^{-m}h^mD_{w,h}f_w^O$, this gives
\eqref{ana:finite-witness-gap}.  The coefficients in
\eqref{ana:normalized-statistic} have absolute sum one and every mean is
in $[-1,1]$, proving the claimed normalization.
\end{proof}

The statistic uses at most $2^m$ histories, each prepared anew from
vacuum; identical histories may be merged.  All nonzero intervals last
$h$.  The signs in \eqref{ana:normalized-statistic} are classical
postprocessing weights.  This statement establishes finite-duration
separation in the exact model.  The potentially very small gap in
\eqref{ana:finite-witness-gap} remains a precision requirement, and no
efficient reconstruction or sample-complexity guarantee follows.

% Suggested complete appendix based solely on retained DRE4, Sections 1--5.
% Adapt labels and notation to the manuscript; this is supporting draft text.
\section{A common three-excitation module for strongly regular cones}
\label{app:cone}
\subsection{Classical and root-only nonlinear controls}

For a cone over an $n$-vertex $d$-regular base, the deterministic classical
mean-field equations in the rotating frame restrict to root amplitude
$u$ and common base amplitude $v$:
\begin{equation}\label{cone:classical-control}
 i\dot u=Jn v+U|u|^2u+\beta(t),\qquad
 i\dot v=Ju+Jd v+U|v|^2v.
\end{equation}
The vector field of the full system is tangent to this subspace, and
zero initial field lies in it. Uniqueness of the ordinary differential
equation keeps the trajectory in this subspace. Hence its root output
depends on the base only through $n,d$, without a weak-drive assumption.
This statement concerns the specified deterministic initial condition;
it does not assert blindness of all possible classical probes.

For the separate quantum control with interactions only at the root,
let $h$ be the one-particle hopping matrix and
$\mathcal K=\operatorname{span}\{h^m e_r:m\ge0\}$.
Self-adjointness makes $\mathcal K$ and $\mathcal K^\perp$ invariant.
The quadratic many-body Hamiltonian splits over
$\mathcal F(\mathcal K)\otimes\mathcal F(\mathcal K^\perp)$, and the root
ladder and root-only polynomials act on the first factor.
Starting from vacuum, all root experiments therefore remain in
$\mathcal F(\mathcal K)\otimes|0\rangle_{\mathcal K^\perp}$.
For a regular cone, $\mathcal K$ is spanned by the root and the uniform
base mode, and its one-particle matrix depends only on $n,d,J$.
Root-only Kerr consequently cannot expose the dark complement.
The homogeneous interior collision term in the main model removes this
particular invariant-factor argument; the reconstruction proof, rather
than that observation alone, establishes full identification.

\subsection{The common module and its physical Gram matrix}
Let $A$ be the adjacency matrix of a simple strongly regular graph with
parameters $(n,d,\lambda,\mu)$, where $0<d<n-1$. Set
$\alpha=d-\mu$ and $\beta=\lambda-\mu$. Then
\begin{equation}
 A\mathbf1=d\mathbf1,\qquad A^2=\alpha I+\beta A+\mu\mathbf1\mathbf1^{\mathsf T}.
\end{equation}
Represent interior Fock vectors by creation polynomials: $x_i$ represents
$a_i^\dagger$ and $a_i$ acts as $\partial_i$. The physical inner product is
$\langle x^\eta,x^\xi\rangle=\delta_{\eta\xi}\prod_i\eta_i!$.
Define
\begin{align}
 B&=\sum_i x_i,&y&=Ax,\\
 T&=\sum_{ij}A_{ij}x_i\partial_j,&
 D&=\tfrac12\sum_i x_i^2\partial_i^2,&L&=\sum_i\partial_i.
\end{align}
In particular $L$ is the adjoint of multiplication by $B$ in this metric.
Consider the following spanning lists, which need not be linearly independent:
\begin{align}
 \mathcal K_0&=(1),&\mathcal K_1&=(B),\\
 \mathcal K_2&=(Q_0,Q_1,Q_2),&
 (Q_0,Q_1,Q_2)&=\left(\sum_i x_i^2,\sum_i x_i y_i,B^2\right),\nonumber\\
 \mathcal K_3&=(C_0,\ldots,C_6),&&\nonumber
\end{align}
where
\begin{align}
 C_0&=\sum_i x_i^3,&C_1&=\sum_i x_i^2 y_i,\\
 C_2&=\sum_i x_i y_i^2,&C_3&=\sum_i y_i^3,\\
 C_4&=BQ_0,&C_5&=BQ_1,&C_6&=B^3.
\end{align}
All $T,D,L$ actions are specified in Table~\ref{tab:cone-actions}; for the
first two lists, $T1=D1=L1=0$, $TB=dB$, $DB=0$ and $LB=n$.
Multiplication by $B$ sends $1$ to $B$, $B$ to $Q_2$, and
$(Q_0,Q_1,Q_2)$ to $(C_4,C_5,C_6)$.

\begin{table*}[t]
\centering\small
\caption{Parameter-only actions on the low-degree interior spanning lists.
The lists may have dependencies; their physical Gram matrices below are part
of the argument.}
\label{tab:cone-actions}
\begin{tabular}{@{}c l l l@{}}
\toprule
Input & $T$ & $D$ & $L$\\
\midrule
$Q_0$ & $2Q_1$ & $Q_0$ & $2B$\\
$Q_1$ & $2\alpha Q_0+2\beta Q_1+2\mu Q_2$ & $0$ & $2dB$\\
$Q_2$ & $2dQ_2$ & $Q_0$ & $2nB$\\
$C_0$ & $3C_1$ & $3C_0$ & $3Q_0$\\
$C_1$ & $\alpha C_0+\beta C_1+2C_2+\mu C_4$ & $C_1$ & $dQ_0+2Q_1$\\
$C_2$ & $2\alpha C_1+2\beta C_2+C_3+2\mu C_5$ & $C_1$ & $\alpha Q_0+(\beta+2d)Q_1+\mu Q_2$\\
$C_3$ & $\begin{aligned}3\alpha C_2+3\beta C_3+3\mu\alpha C_4\\{}+3\mu\beta C_5+3\mu^2C_6\end{aligned}$
 & $3\alpha C_0+3\beta C_1+3\mu C_4$ & $\begin{aligned}3d\alpha Q_0+3d\beta Q_1\\{}+3d\mu Q_2\end{aligned}$\\
$C_4$ & $dC_4+2C_5$ & $2C_0+C_4$ & $nQ_0+2Q_2$\\
$C_5$ & $2\alpha C_4+(d+2\beta)C_5+2\mu C_6$ & $2C_1$ & $nQ_1+2dQ_2$\\
$C_6$ & $3dC_6$ & $3C_4$ & $3nQ_2$\\
\bottomrule
\end{tabular}
\end{table*}

Each table entry follows by differentiating the displayed polynomials and
using $A_{ii}=0$, $A_{ij}^2=A_{ij}$, symmetry, and the strongly regular
identity. For example,
\begin{align}
 TC_1&=2\sum_i x_i y_i^2+\sum_i x_i^2(A^2x)_i\\
 &=2C_2+\alpha C_0+\beta C_1+\mu C_4,\nonumber\\
 DC_2&=\sum_{ij} A_{ij}x_i x_j^2=C_1.
\end{align}
In the second calculation the zero diagonal eliminates the term in which
the two differentiated factors have the same formal index.

The Gram matrices of the first three lists are $G_0=(1)$, $G_1=(n)$, and
\begin{equation}
 \label{eq:cone-gram2}
 G_2=2\begin{pmatrix}n&0&n\\0&nd&nd\\n&nd&n^2\end{pmatrix}.
\end{equation}
A compact complete specification of $G_3$ avoids a large seven-by-seven
polynomial display. For $r=0,1,2,3$, let $\ell_r$ be the length-three list
with $3-r$ zeros and $r$ ones. For $r,s\le3$,
\begin{equation}
 \label{eq:cone-gram3}
 (G_3)_{rs}=\sum_\tau c_\tau\sum_{\pi\in S_3}
 \prod_{k=1}^3(M_\tau)_{\ell_r(k),\ell_s(\pi(k))},
\end{equation}
where the rows and columns of $M_\tau$ are indexed by $0,1$, and
\begin{equation}
\begin{aligned}
 c_{=}&=n,&M_{=}&=\begin{pmatrix}1&0\\0&d\end{pmatrix},\\
 c_{\sim}&=nd,&M_{\sim}&=\begin{pmatrix}0&1\\1&\lambda\end{pmatrix},\\
 c_{\not\sim}&=n(n-d-1),&M_{\not\sim}&=\begin{pmatrix}0&0\\0&\mu\end{pmatrix}.
\end{aligned}
\end{equation}
This is the permanent pairing of three annihilation and creation factors,
with the three possibilities for their base vertices: equal, adjacent, or
distinct and nonadjacent. It retains repeated-factor multiplicities.
For $r\le3$ and $s\le2$ the remaining cross block is
\begin{equation}
 (G_3)_{r,s+4}=\langle LC_r,Q_s\rangle,
\end{equation}
obtained from the last column of the action table and $G_2$. With
$c=(1,d,n)$, the lower block is
\begin{equation}
 (G_3)_{r+4,s+4}=n(G_2)_{rs}+4n c_r c_s,
 \qquad 0\le r,s\le2.
\end{equation}
Indeed $[L,B]=n$ and $LQ_s=2c_sB$. These equations specify all entries of the
common positive-semidefinite Gram matrix, including degenerate cases.

For either base $A$, let $E_A$ map a coefficient vector in one list to its
Fock vector. Equal parameters imply $E_A^*E_A=G_q=E_{A'}^*E_{A'}$.
Thus $\ker E_A=\ker G_q=\ker E_{A'}$, and the prescription
$E_Av\mapsto E_{A'}v$ is well defined and isometric. The common action
tables intertwine the operators on these quotient spaces. This step is
necessary: equality of matrices in dependent spanning lists by itself would
not establish physical equivalence.

Writing $z$ for the root creation variable, use the full span
\begin{equation}
 \mathcal V_A=\bigoplus_{r+q\le3}z^r\operatorname{span}\mathcal K_q(A).
\end{equation}
Its mutually orthogonal blocks have Gram matrices $r!G_q$; the coordinate
counts in total sectors $0,1,2,3$ are at most $1,2,5,12$. On this span,
\begin{equation}
 T_C=T+zL+B\partial_z,\qquad
 D_C=D+\tfrac12z^2\partial_z^2.
\end{equation}
The tables close both expressions. They also intertwine root annihilation
$\partial_z$, root creation $z$ when the destination remains below the cap,
and compressed root matrix units. The isometry preserves the vacuum.
Since each total-number block is finite dimensional, intertwining
$JT_C+UD_C$ also intertwines its exponential at every time. The same holds
for each capped coherent-drive segment, and hence for arbitrary finite
sequences and their root readouts. This proves equality of the capped
vacuum-started root processes. It does not assert that an uncapped finite
coherent drive has no population above three excitations.

\section{From the common capped process to a photon-counting bound}
\label{app:counting}
This section uses the retained positive-path truncation argument. Let
$\mathcal N$ be total number and $\Pi_K=\mathbf1_{\mathcal N\le K}$.
The undriven Hamiltonian preserves number; its restrictions to fixed number
are finite Hermitian matrices. Starting at vacuum, use the same drive
Hamiltonian convention as in the main text,
\begin{equation}
 H_0+\beta(t)a_r^\dagger+\overline{\beta(t)}a_r,
 \qquad F=\int|\beta(t)|\,dt.
\end{equation}
The capped dynamics use compressed drift and ladders, so they are unitary
on the cap; they are not postselection of the full final state. Free waiting
contributes zero to $F$.

Pass to the interaction picture of the number-preserving drift. Upward and
downward blocks have norms at most $|\beta|\sqrt{j+1}$ and
$|\beta|\sqrt j$ respectively. For $m$ drive insertions, the ordered
absolute time integral is $F^m/m!$. The sum of path majorants
therefore equals the positive one-mode oscillator expression
\begin{equation}
 u_j(F)=\langle j|e^{F(b+b^\dagger)}|0\rangle
 =e^{F^2/2}\frac{F^j}{\sqrt{j!}}.
\end{equation}
This auxiliary exponential is not unitary and its entries are not physical
probability amplitudes. With
$\mathsf L_K=\Pi_K^{(1)}(b+b^\dagger)\Pi_K^{(1)}$ on the one-mode cap, put
\begin{equation}
 v_j(F)=\langle j|e^{F\mathsf L_K}|0\rangle
 \quad(0\le j\le K),\qquad v_j=0\quad(j>K).
\end{equation}
Coefficientwise, $0\le v_j\le u_j$; $u_j-v_j$ counts paths that have
left the cap, including paths that later return. The positive series is
summable for every finite $F$. In particular,
\begin{align}
 \mathcal B_K(F)
 &:=\sum_j(u_j^2-v_j^2)\label{eq:count-envelope}\\
 &=e^{2F^2}-\langle0|e^{2F\mathsf L_K}|0\rangle.
 \nonumber
\end{align}

For a bounded Hermitian observable $O$ commuting with total number, every
contributing bra/ket pair has the same endpoint sector. The pairs for which
both paths remain below the cap cancel between the full and capped
expectations. Bounding the remaining pairs by their positive path weights
therefore gives
\begin{equation}
 |\langle O\rangle-\langle O\rangle_K|
 \le\|O\|\,\mathcal B_K(F).
\end{equation}
All regroupings are justified by the summable majorant. Both physical
states have norm one. Subtracting the midpoint of the spectrum from $O$
thus replaces $\|O\|$ by half its spectral width. In particular, each
root-count event projector has width one. Taking the supremum over events,
rather than summing termwise bounds over infinitely many outcomes, yields
\begin{equation}
 \operatorname{TV}(p,p_K)\le
 \min\{1,\tfrac12\mathcal B_K(F)\}.
 \label{eq:count-cap-tv}
\end{equation}
For a root-only operator, commuting with total number means being diagonal
in root occupation. The argument does not bound arbitrary phase-sensitive
root coherences in this way.

If two systems have the same capped root process, their capped root-count
distributions agree for every common waveform. The triangle inequality
and the trivial total-variation bound then give
\begin{equation}
 \operatorname{TV}(p_G,p_{G'})\le
 \varepsilon_K(F):=\min\{1,\mathcal B_K(F)\}.
 \label{eq:count-pair-tv}
\end{equation}
Appendix~\ref{app:cone} supplies this premise at $K=3$ for same-parameter
strongly regular cones. Equality of a scalar return function or of a finite
moment list alone would not supply it.

Odd vacuum moments of $b+b^\dagger$ vanish, and the even moment of order
$2m$ is $(2m-1)!!$. Hence
\begin{equation}
\begin{aligned}
 \mathcal B_K(F)
 =\sum_{m\ge K+1}
 &\big[(2m-1)!!-(\mathsf L_K^{2m})_{00}\big]\\
 &\hspace{-1em}\times\frac{(2F)^{2m}}{(2m)!}.
\end{aligned}
\end{equation}
Every coefficient is nonnegative. At length $2K+2$ the unique first omitted
path rises $K+1$ times and then descends, with weight $(K+1)!$. Therefore
\begin{equation}
 \mathcal B_K(F)=
 \frac{2^{2K+2}(K+1)!}{(2K+2)!}F^{2K+2}
 +O(F^{2K+4}),
\end{equation}
and specifically
\begin{equation}
 \mathcal B_3(F)=\frac{16}{105}F^8
 +O(F^{10}).\label{eq:count-small-area}
\end{equation}
This includes out-and-back excursions. A bound based only on final
population above the cap would omit those terms.

Finally, consider $s$ adaptive trials. Each starts in vacuum, uses a
waveform of area at most $F$, and ends with one root photon-count
measurement. The waveform can depend on all preceding classical outcomes;
arbitrary number-preserving waits are allowed. While two coupled
transcripts agree, the same decision rule selects the same next waveform,
and a maximal coupling keeps the next outcomes equal with conditional
probability at least $1-\varepsilon$, where
$\varepsilon=\varepsilon_3(F)<1$. Induction and the coupling
inequality give
\begin{equation}
 \operatorname{TV}(P_G^{(s)},P_{G'}^{(s)})
 \le1-(1-\varepsilon)^s.
\end{equation}
The optimal equal-prior error is $(1-\operatorname{TV})/2$, so
\begin{equation}
 P_{\rm error}\ge\tfrac12(1-\varepsilon)^s,
 \qquad
 s\ge\frac{\log(2\eta)}{\log(1-\varepsilon)}
 \label{eq:count-trials}
\end{equation}
is necessary for error at most $\eta<1/2$. Together with
\eqref{eq:count-small-area}, this is a necessary
$\Omega(F^{-8})$ trial scaling as $F\downarrow0$.
It is neither a sufficient nor an optimal sample bound and does not cover
intermediate quantum measurements, nonvacuum preparations, or phase-sensitive
readout. Independently randomized unrecorded phase can erase a phase
reference; a fixed unknown phase is a different nuisance model.

\paragraph{Conservative numerical example.}
At $F=0.1$, the retained outward rational estimate is $\mathcal B_3(F)\le1.538100316551997\times10^{-9}$. Substitution in \eqref{eq:count-trials} rules out error at most $5\%$ for every strategy in the stated class with at most $1{,}495{,}351{,}097$ trials. This integer is conservative; it is neither an achievable sample budget nor a bound on phase-sensitive protocols.

\section{The finite symbolic certificate for the four-clique witness}
\label{app:four}

This appendix specifies the retained computer-assisted step behind
\eqref{eq:clique-witness}. Its arbitrary-size reduction rules are
derived below; their finite enumeration is supplied with the manuscript.
The calculation does not infer universality from a list of example
graphs, and it is not included in the Lean coverage. The representation
belongs to the established scaffold and graph-tensor framework developed
by Martin~\cite{martin2021scaffolds}, including all-map sums and tensor
gluing. We use that type of representation for a specific collision and
hopping recurrence, without claiming a new general tensor formalism.

Let $A$ be a simple strongly regular base adjacency, and set
$\alpha=d-\mu$, $\beta=\lambda-\mu$, $\gamma=\mu$.
The parameter polynomials are evaluated on actual strongly regular
tuples, which satisfy $(n-d-1)\mu=d(d-\lambda-1)$.
Algebraically different polynomial normal forms may therefore represent
the same function on this parameter set.
Use creation polynomials with root variable $z$, interior variables
$x_i$, hopping $T=\sum_{ij}(A_C)_{ij}x_i\partial_j$ on the cone
(with $x_r=z$), and collision
$D=\tfrac12\sum_i x_i^2\partial_i^2$.
The drift is $H_G=JT+UD$.
The degree-four sector is finite, and its metric is
\begin{equation}\label{four:metric}
 \langle x^{\boldsymbol m},x^{\boldsymbol m'}\rangle
 =\delta_{\boldsymbol m,\boldsymbol m'}\prod_i m_i!.
\end{equation}

\subsection{Marked patterns and exact reduction rules}

For a finite simple pattern $F$ with nonnegative integer marks $e_v$
of total $q\le4$, define
\begin{equation}\label{four:pattern}
 \mathcal P_{F,e}
 =z^{4-q}\sum_{\phi:V(F)\to V(X)}
       \prod_{uv\in E(F)}A_{\phi(u),\phi(v)}
       \prod_{v\in V(F)}x_{\phi(v)}^{e_v}.
\end{equation}
The maps are arbitrary, not injective. Duplicate adjacency factors
collapse because $A_{ij}^2=A_{ij}$; a loop gives zero.
An unmarked isolated vertex can be summed out with factor $n$, and an
unmarked degree-one vertex with factor $d$.
For an unmarked degree-two vertex with neighbors $u,v$, the identity
\begin{equation}\label{four:reduction}
 \sum_j A_{ij}A_{jk}
       =\alpha\delta_{ik}+\beta A_{ik}+\gamma
\end{equation}
replaces its sum by three terms: identify $u,v$ with factor $\alpha$;
insert an edge $uv$ with factor $\beta$; or delete the vertex with
factor $\gamma$. Marks add under identification and any resulting
loop annihilates that term. The diagonal term in
\eqref{four:reduction} must be retained. Each operation reduces the
number of formal vertices, so the process terminates. No uniqueness of
the terminal spanning description is needed.

The hopping action follows by applying $x_i\partial_j$ to
\eqref{four:pattern}. A root-to-base hop adds an isolated mark-one
vertex with coefficient $4-q$. A base-to-root hop lowers a positive
mark $e_v$ by one with coefficient $e_v$. A base-to-base hop lowers
that mark and adds an adjacent mark-one vertex, again with coefficient
$e_v$. Reduction by \eqref{four:reduction} follows each operation.
The collision action contains the unchanged pattern with coefficient
\begin{equation}\label{four:collision-diagonal}
 {4-q\choose2}+\sum_v {e_v\choose2},
\end{equation}
and, for every unordered distinct pair of formal vertices $u,v$, the
pattern with $u,v$ identified, with coefficient $e_u e_v$.
This last contribution is necessary when distinct formal factors map
to the same physical site. It follows from
\begin{equation}\label{four:collision-identity}
 {\sum_{v:\phi(v)=i}e_v\choose2}
  =\sum_{v:\phi(v)=i}{e_v\choose2}
       +\sum_{u<v:\phi(u)=\phi(v)=i}e_u e_v.
\end{equation}
These are exact algebraic rules for every base with the stated
parameters, including imprimitive cases.

For the Gram pairing of two patterns with the same $q$, list their
$q$ marked polynomial legs, including repetitions. For each of the
$q!$ bijections of the two leg lists, identify paired vertices, remove
marks, and multiply the resulting graph homomorphism sum by $(4-q)!$.
Then reduce its unmarked vertices. This is precisely the metric
\eqref{four:metric}: a pair of assignments with the same occupation
has $\prod_i m_i!$ matching leg bijections. Unequal $q$ have unequal
root occupations and zero inner product.

\subsection{Finite enumeration and the active terms}

Beginning with $z^4$, the successive supports under $JT+UD$ through
depth eleven have sizes
\begin{equation}\label{four:supports}
 1,2,3,5,8,11,15,19,24,27,30,33.
\end{equation}
All states through depth ten use the thirty-pattern list. The finite
certificate enumerates all 384 ordered same-$q$ Gram entries for that
list, with their full parameter polynomials. Exactly three have a
nonparameter remainder, and each remainder is a multiple of
$h_4=\operatorname{hom}(K_4,X)$.

Denote by $\mathcal P$ the path on four vertices with mark one at each
vertex. Denote by $\mathcal Q$ the three-leaf star with unmarked center,
two mark-one leaves, and one mark-two leaf. Both first occur at depth
ten, with coefficients
\begin{equation}\label{four:active-coefficients}
 c_{\mathcal P}=126720J^7U^3,
 \qquad c_{\mathcal Q}=120384J^7U^3.
\end{equation}
\begin{figure}[tb]
\centering\includegraphics[width=0.96\textwidth]{motif_pairing.pdf}
\caption{Where the four-clique term enters. The marked path $\mathsf P$ and marked star $\mathsf Q$ first occur in the depth-ten state polynomial. Pairing two such states produces the first nonparameter terms at drift moment twenty. Vertex numbers denote polynomial marks on formal patterns; their maps into the base graph are arbitrary. The coefficients in $J$ and $U$ are algebraic weights, not a count of physical pulses.}\label{fig:motif-pairing}
\end{figure}

Modulo polynomials depending only on the strongly regular parameters,
the three exceptional entries are
\begin{equation}\label{four:active-grams}
 \langle\mathcal P,\mathcal P\rangle\equiv2h_4,
 \qquad\langle\mathcal P,\mathcal Q\rangle
       \equiv\langle\mathcal Q,\mathcal P\rangle\equiv4h_4.
\end{equation}
Every other entry, including
$\langle\mathcal Q,\mathcal Q\rangle$, is parameter-only.
The three displayed terms do not alone establish this last statement:
the complete finite table and the rules generating it are an essential
part of the computer-assisted proof.

Self-adjointness in the metric \eqref{four:metric} gives
\begin{equation}\label{four:moment-split}
 \mu_\ell=\frac1{24}
  \langle H_G^{\lfloor\ell/2\rfloor}z^4,
          H_G^{\lceil\ell/2\rceil}z^4\rangle.
\end{equation}
For $\ell<20$, at least one state has depth below ten, so no exceptional
Gram entry contributes. For $\ell=20$,
\begin{equation}\label{four:moment20}
 \mu_{20}=B_{20}(n,d,\lambda,\mu;J,U)
    +\frac{2c_{\mathcal P}^2+8c_{\mathcal P}c_{\mathcal Q}}{24}h_4,
\end{equation}
where $B_{20}$ is a parameter polynomial. Every homomorphism from $K_4$
to a loopless graph is injective, and $h_4=24c_4$.
The coefficient calculation
\begin{equation}\label{four:integer-coefficient}
 2(126720)^2+8(126720)(120384)=154156400640
\end{equation}
proves \eqref{eq:clique-witness} after subtracting equal-parameter
instances. The formula is polynomial in $J,U$; positivity makes its
difference nonzero when the four-clique counts differ.

The finite return amplitude is entire, so its difference begins with
\begin{equation}\label{four:return-leading}
 \langle4_r|e^{-itH_G}|4_r\rangle
 -\langle4_r|e^{-itH_{G'}}|4_r\rangle
 =\frac{154156400640J^{14}U^6\Delta c_4}{20!}t^{20}
       +O(t^{21}).
\end{equation}
The sign is positive because $(-i)^{20}=1$. This proves a finite-sector
distinction, without giving a useful uniform gap or proving completeness
of four-particle returns. Its root-response interpretation uses the
previous observation argument; it assumes no direct preparation of
$|4_r\rangle$ in an uncapped coherent-drive experiment.

\subsection{Supplied certificate and its limits}

The retained certificate is included without modification under
\path{retained/DRE7/}. The principal files are
\path{results/universal_states.json},
\path{results/universal_transitions.json},
\path{results/universal_gram.json}, and
\path{BASIS_CERTIFICATE.md}; the directory also contains the generator,
direct labelled-polynomial checks, and independent Fock recurrence.
The reproduction note identifies their original entry points and saved
results. For this manuscript the complete universal symbolic generator
was rerun; its five output JSON files matched the retained originals
byte for byte. The separate graph-example and labelled Fock programs
retain their supplied execution evidence and were not freshly rerun.
Its arbitrary-size conclusion rests on the symbolic reduction and
complete finite certificate, rather than on numerical graph examples.
A separate direct occupation-tuple implementation, supplied with this revision, reproduces the concrete rook--Shrikhande moments through order twenty at $J=U=1$, including the gap $1{,}233{,}251{,}205{,}120$. It does not use the scaffold code. This independently checks that example, but does not replace the arbitrary-size symbolic certificate or constitute a formal verification of it.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000015&version=1}{Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1196}{merged Lean Pool PR~\#1196} cover Theorem~1. Equality of both bounded root quadrature responses at every positive root-occupation cutoff, for every permitted drive word and nonnegative duration vector, implies rooted graph isomorphism under the manuscript hypotheses. The low-excitation results have separate scopes.
\par

\section*{Research method, authorship, and availability}\label{sec:contributions}
Mark Gladden directed the AbPh research programme and manuscript preparation through EQP AI, including the prototype workflow, research constraints, and decisions about development, criticism, and formal verification. AI systems contributed substantively to hypothesis development, mathematical derivations, proof drafts, scientific code, literature comparison, criticism, scoped Lean formalization, and writing. The retained record includes internal scientific critics and a historical blinded assessment of the original result and its first extension. Those internal AI procedures are not external human peer review or a fresh blinded review of the full developed manuscript.

The author acknowledges the cited researchers whose identification, quantum-walk, polynomial-control, and bosonic-analysis results provide the setting and methods used here, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. No experiment is reported, and numerical checks are not represented as independent verification of the infinite-dimensional arguments.

The companion package supplies editable sources and figures, the retained cumulative research and accepted formal-evidence bundle, exact checks, a claim-to-source map, and a deferred-findings note. Its source/version index identifies the saved comparison texts and original URLs; newly identified comparisons are linked there. A public archival identifier has not yet been assigned. The formal sources are accompanied by their recorded dependencies and build evidence, but a portable clean-machine build has not been tested.

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}